%% file: signable-block-designs-v1.0.0/main.tex
\documentclass[11pt]{article}
\usepackage[letterpaper,margin=1.04in,headheight=16pt]{geometry}
\IfFileExists{glyphtounicode.tex}{\input{glyphtounicode}\pdfgentounicode=1}{}
\usepackage{amsmath,amsthm,amssymb,microtype,xcolor,fancyhdr,booktabs,graphicx,array}
\definecolor{pine}{RGB}{10,89,84}
\usepackage[colorlinks,allcolors=pine,pdftitle={Signings of block designs are guaranteed only for triples},pdfauthor={Jeffery Kline}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\head}[1]{\par\medskip\noindent{\bfseries #1.}\ }
\newcommand{\B}{\mathcal B}
\newcommand{\F}{\mathbb F}
\newcommand{\Z}{\mathbb Z}
\newcommand{\one}{\mathbf 1}
\newcommand{\abs}[1]{\lvert#1\rvert}
\allowdisplaybreaks

\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries Signings of block designs are guaranteed only for triples\par}
\vspace{10pt}
{\large Jeffery Kline\par}
\vspace{4pt}
{\small January 4, 2027\\[3pt]Version 1.0.0\quad\href{https://doi.org/10.5281/zenodo.25967112}{doi:10.5281/zenodo.25967112}\\[2pt]First public release and DOI: January 4, 2027 (UTC)\par}
\end{center}
\vspace{6pt}
\input{abstract}

\section{Introduction}\label{sec:intro}

Take the incidence matrix of a block design, with a row for each block and a column for each point, and replace every $1$ by $+1$ or $-1$. If the signs can be chosen so that the columns of any two distinct points are orthogonal, the design is \emph{signable}, and the signed matrix is a Bhaskar Rao design over the group of order two. Each column of a signed matrix is then a $\pm1$ vector on the blocks through its point, and two columns meet in the blocks through both points, where their products must cancel: exactly half of them are $-1$. Hadamard matrices give the full-support case, and a weighing matrix whose support is a block design is a signed design of this kind.

Bhaskar Rao designs are usually studied by their parameters: for which $v$, $k$ and $\lambda$ does \emph{some} signed $2$-$(v,k,\lambda)$ design exist? De Launey~\cite[Definition~1.1]{dl} separated this from a second problem: given a balanced incomplete block design, decide whether \emph{it} is signable. He characterized the signable twofold triple systems, which gives a linear-time test~\cite[Theorem~4.6 and Corollary~4.7]{dl}, and asked how much of the answer is carried by the sizes of block intersections~\cite[p.~74]{dl}. Small designs already show that the two problems differ. De Launey and Sarvate~\cite{dls} proved that no $2$-$(10,4,2)$ design is signable; Chaudhry and Seberry~\cite{cs} reported exhaustive searches excluding signings of eight of the $21$ nonisomorphic $2$-$(10,5,4)$ designs and exhibited signings of the other thirteen.

We ask when the answer to de Launey's second problem is always yes.

\begin{theorem}\label{main}
Let $k\ge3$ and $\lambda\ge1$. Every simple $2$-$(v,k,\lambda)$ design, at every order $v$, is signable if and only if $k=3$ and $4\mid\lambda$. For every other pair $(k,\lambda)$ there are simple $2$-$(v,k,\lambda)$ designs with no signing for infinitely many $v$, and in fact for every sufficiently large admissible $v$. The same holds when repeated blocks are allowed.
\end{theorem}

So beyond triples no fixed index guarantees a signing at every order, and for triples exactly the indices divisible by four do. Figure~\ref{fig:map} shows which argument decides each pair $(k,\lambda)$. Odd $\lambda$ fails for the trivial reason that an odd number of products cannot cancel. The content lies at even $\lambda$.

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{fig-map.pdf}
\caption{Which argument decides each pair $(k,\lambda)$ in Theorem~\ref{main}. Only the shaded cells, triples of index divisible by four, guarantee a signing (Corollary~\ref{cor:triples}). At odd index (dots) no pair can balance, and simple designs exist by a theorem of Hartmann. In the other cells Proposition~\ref{completion} completes one of the following to a simple design with no signing: the cyclic triple family of Lemma~\ref{cyclic} (C) when $k=3$ and $\lambda\equiv2\pmod4$; the sunflower of Lemma~\ref{sunflower} (S) when $k\ge4$ and either $\lambda\equiv2\pmod4$ or $\lambda<k-1$; and the ring of Lemma~\ref{ring} (R) when $k\ge4$, $4\mid\lambda$ and $\lambda\ge k-1$. The line marks $\lambda=k-1$: cells to its right have $\lambda\ge k-1$. The index is fixed as $v$ grows; at index at least $C_kv$ every design with $4\mid\lambda$ is signable (Corollary~\ref{density:designs}).}\label{fig:map}
\end{figure}

\head{Triples}
For triples the condition is local. Call two block occurrences \emph{linked} if they share at least two points, and call the classes of the equivalence relation generated by linking the \emph{shared-pair components}.

\begin{theorem}\label{triples}
A finite family of triples, repeated triples allowed, in which every pair of points lies in an even number of triples is signable if and only if every shared-pair component has a number of triples divisible by four.
\end{theorem}

In a triple system of index $\lambda$ a component of $d$ triples covers $3d/\lambda$ distinct pairs, so $4\mid d$ whenever $4\mid\lambda$ (Corollary~\ref{cor:triples}). Necessity is a parity count that de Launey made for designs~\cite[(5.1)]{dl}, and his linear-time test is the case of index two. Sufficiency also follows from the parity-factor criterion of Kim and O~\cite[Theorem~1.2(a)(i)]{ko}, which follows Kano's factor theorem, applied to the bipartite incidence graph of pairs and triples (Remark~\ref{rem:ko}). We give a direct proof: pair up the occurrences of each pair to obtain a cubic multigraph without bridges, merge components that share a label by matching across, and orient the result with every indegree even. The same argument counts the signings exactly (Proposition~\ref{count}).

\head{Two obstructions}
For larger blocks the failures come from two configurations. The pairs used in each contradiction already occur $\lambda$ times, so their occurrences cannot change in any completion of the same index.
\begin{itemize}
\item A \emph{sunflower}: $\lambda$ blocks $C\cup\{x_i\}$ with a common core $C$ of $k-1$ points and distinct further points $x_i$, so that any two of the blocks meet exactly in $C$. It is signable on its core pairs exactly when there are $k-1$ mutually orthogonal $\pm1$ vectors of length $\lambda$ (Lemma~\ref{sunflower}). This fails when $\lambda\equiv2\pmod4$ or $\lambda<k-1$.
\item A \emph{ring}: $m$ blocks $\{a,b,u_i,u_{i+1}\}$ around a cycle $u_0,\dots,u_{m-1}$, with a grid of extra blocks at each $u_i$; for $k>4$ each block gets $k-4$ new points of its own. Multiplying all the signed products on the pairs of one grid shows that consecutive ring blocks give the pair $ab$ the same product, so all $m$ products at $ab$ agree and cannot cancel (Lemma~\ref{ring}). This works for every $m=\lambda$ divisible by four.
\end{itemize}
The name \emph{sunflower} comes from extremal set theory, where a family of sets whose pairwise intersections all equal one set, the core, is called a sunflower. Erd\H{o}s and Rado introduced such families in 1960 as $\Delta$-systems and proved that every sufficiently large family of sets of a given size contains a sunflower with a prescribed number of sets, the sunflower lemma~\cite{erdosrado}. The earliest use of the name that we found is the title of a 1981 paper of Deza and Frankl~\cite{dezafrankl}, and Alweiss, Lovett, Wu and Zhang substantially improved the bound in the sunflower lemma~\cite{alwz}. We have not seen the term in the literature on Bhaskar Rao designs. We use only the configuration, not the lemma. The name \emph{ring} is ours.
The ring, and the sunflower at $\lambda\equiv2\pmod4$ (through a triangle in the core), follow from one identity (Lemma~\ref{product}), which restates de Launey's product equations for arbitrary multiplicities: the product of all signed products on a set $H$ of balanced pairs is $(-1)^{\sum_{e\in H}m_e/2}$, and each block contributes a product of its signs raised to the degrees of $H$ inside it. The bound $\lambda\ge k-1$ follows from rank. Proposition~\ref{completion} embeds each configuration in simple designs of infinitely many orders, using an embedding theorem of Colbourn, Hamm, Lindner and Rodger~\cite{chlr}, a finite-field blow-up and supersimple designs of Hartmann~\cite{hartmann}.

\head{Density and the parity test}
In the examples of Theorem~\ref{main} the index is fixed, so the pair counts stay bounded as the order grows. For a family with even pair counts, in which each pair $e$ occurs $m_e$ times, the \emph{parity test} asks whether the vector $(m_e/2\bmod 2)_e$ lies in the span over $\F_2$ of the block stars, the vectors that record the pairs through one point inside one block occurrence (Section~\ref{sec:parity}). Every signing passes it, and so does every family whose pair counts are all divisible by four. Once each pair occurs often enough compared with the number of points in the blocks through it, passing the test is also sufficient.

\begin{theorem}\label{density}
Fix $k\ge3$. There is a constant $C_k$ with the following property. Let a finite family of sets of size at most $k$ be given, repeated sets allowed, and for each pair $e$ that occurs let $d_e$ be the number of points in the union of the blocks containing $e$. If every such pair has $m_e$ even and $m_e\ge C_kd_e$, then the family is signable if and only if it passes the parity test.
\end{theorem}

The proof gives no explicit value of $C_k$. It prescribes the number of negative products at every pair, not only balance (Proposition~\ref{density:counts}), and its main tools are the forbidden-intersection theorem of Frankl and R\"odl~\cite{franklrodl} and the Lov\'asz local lemma. For triples Theorem~\ref{triples} gives more. Since $d_e\le v$, pair counts of at least $C_kv$ suffice; in particular every $2$-$(v,k,\lambda)$ design with $4\mid\lambda$ and $\lambda\ge C_kv$ is signable, repeated blocks allowed (Corollary~\ref{density:designs}). So beyond triples a fixed index never guarantees a signing at every order, but at each order an index divisible by four and at least $C_kv$ does. The linear order cannot be lowered for families: for each $k\ge4$ there are simple families of $k$-sets that pass the parity test and have no signing, although every pair of points occurs a multiple of four times and at least $(v-k)/8$ times (Proposition~\ref{density:sharp}). The same is true for simple designs, in which all pairs occur equally often: for each $k\ge4$ there is $\eta_k>0$ such that at every sufficiently large order some simple $2$-$(v,k,\lambda)$ design has no signing, for every admissible $\lambda\le\eta_kv$ divisible by four (Theorem~\ref{linear:designs}). So for $k\ge4$, all sufficiently large $v$ and simple designs whose index is divisible by four, a signing is guaranteed once $\lambda\ge C_kv$ and is not guaranteed at any admissible $\lambda\le\eta_kv$; the constants are not explicit. For $k\ge4$ the families of Proposition~\ref{density:sharp} give the explicit bound $C_k\ge1/8$.

\head{Block intersections}
De Launey characterized signable twofold triple systems by their block-intersection graphs and asked about larger blocks and larger indices~\cite[p.~74]{dl}. The answer: among block sizes $k\ge3$, with the parameters known and repeated blocks allowed, intersections decide signability for every design exactly when $k=3$. For simple designs the same holds for every block size except four, which we leave open.

\begin{theorem}\label{intersections}
For block size $3$, whether a design is signable is determined by its parameters and its block-intersection graphs. For every block size $k\ge4$ there are $v$, $\lambda$ and two $2$-$(v,k,\lambda)$ designs with repeated blocks, one signable and one not, with listings $(B_i)$ and $(B'_i)$ of their blocks such that $\abs{B_i\cap B_j}=\abs{B'_i\cap B'_j}$ for all $i,j$. For every $k\ge5$ there is such a pair of simple designs: at $k=5$ one can take $(v,k,\lambda)=(11,5,4)$, and for each $k\ge6$ one can take $\lambda\equiv2\pmod4$ and designs with opposite outcomes of the parity test.
\end{theorem}

For $k=4$ and for the simple pair at $k=5$ the two designs are related by the map $x\mapsto\frac12(\one^{\mathsf T}x)\one-x$ on four coordinates, the half-neighbourhood complementation of Godsil--McKay switching of graphs~\cite{gm}; for $k\ge5$ we use $I-\frac13zz^{\mathsf T}$ with $z=\one_A-\one_B$ for two triples $A,B$. These maps preserve all inner products of rows. In the designs with repeated blocks the two partners have opposite parity tests; in the simple pair at $k=5$ both pass the parity test and exact signability separates them, as found and checked by computer (Section~\ref{sec:simple}). The simple pairs for $k\ge6$ use the same two maps (the four-point map except at $k=7$); one side fails the parity test and the other is signable, by an existence argument with linear rounding for $k\ge21$ and by certificates checked by computer for $6\le k\le20$ (Propositions~\ref{simple:large} and~\ref{simple:finite}). For simple designs of block size four the question is open.

\head{What is new}
Table~\ref{tab:new} lists the results and the closest earlier work we found. Earlier work gives failures at $v=10$ for $(k,\lambda)=(4,2)$ and $(5,4)$~\cite{dls,cs}, and classical nonexistence results for conference matrices give others (Example~\ref{ex:conference}); Theorem~\ref{main} gives simple failures for every fixed $k\ge4$ and $\lambda\ge1$ at every sufficiently large admissible order. In the sources we screened we found no earlier statement of the classifications in Theorems~\ref{main} and~\ref{intersections}, of the linear density theorem (Theorem~\ref{density}) and its sharpness for families and for simple designs (Proposition~\ref{density:sharp} and Theorem~\ref{linear:designs}), of the simple pairs for every $k\ge6$, or of the ring construction. According to its zbMATH review, the only part of it we have read, Gibbons and Mathon~\cite{gibbonsmathon} enumerated by computer the group signings of symmetric designs on at most $19$ points. Since any two blocks of a symmetric design meet in $\lambda$ points, two symmetric designs with the same parameters, one signable and one not, would already be a simple pair as in Theorem~\ref{intersections}, so that enumeration may contain earlier simple pairs. The distance lemma behind the density theorem (Lemma~\ref{density:distance}) is a consequence of the theorem of Frankl and R\"odl~\cite{franklrodl}. The rank bound and the Hadamard condition behind the sunflower, and embedded unsignable submatrices, have precedents~\cite{ghs}. We could read de Launey and Sarvate~\cite{dls} only through its zbMATH review.

\begin{table}[tp]
\centering\small
\renewcommand{\arraystretch}{1.18}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.17\textwidth}>{\raggedright\arraybackslash}p{0.44\textwidth}>{\raggedright\arraybackslash}p{0.31\textwidth}@{}}
\toprule
Result & Statement & Before this paper\\
\midrule
Theorem~\ref{main} & A signing is guaranteed exactly for $k=3$, $4\mid\lambda$; all other $(k,\lambda)$ fail at infinitely many and at all large admissible $v$ & Failures at $(4,2)$, $v=10$~\cite{dls}, and $(5,4)$, $v=10$~\cite{cs}; for triples, de Launey's necessary condition~\cite[(5.1)]{dl}\\
Theorem~\ref{triples} & Triples with even pair counts: signable iff every shared-pair component has size $\equiv0\pmod4$ & Index two and necessity for designs~\cite{dl}; sufficiency also via parity factors~\cite{ko}\\
Proposition~\ref{count} & Exact count of signings of a triple family by pairings & A counting algorithm at index two~\cite[Theorem~3.1]{dl}\\
Lemmas~\ref{sunflower},~\ref{ring} & Two configurations whose failure survives completion & Rank and Hadamard conditions, embedded unsignable submatrices~\cite{ghs}; no ring found\\
Proposition~\ref{completion} & Simple completion at infinitely many orders & Embedding allowing repeated blocks~\cite{chlr}; supersimple designs~\cite{hartmann}\\
Theorem~\ref{density} & Blocks of size at most $k$, repeats allowed: if every occurring pair has an even count $m_e\ge C_kd_e$, the parity test decides; so designs with $4\mid\lambda\ge C_kv$ are signable & Parity equations for designs~\cite[(3.2)]{dl}; forbidden intersections~\cite{franklrodl}\\
Proposition~\ref{density:sharp} & For $k\ge4$: simple unsignable families that pass the test with all counts divisible by four and at least $(v-k)/8$: the linear order is needed & No such family found\\
Theorem~\ref{intersections} & With parameters known, intersections decide for $k=3$; for each $k\ge4$ they do not (repeated blocks; simple pairs for every $k\ge5$) & Question of de Launey~\cite[p.~74]{dl}; possibly symmetric designs enumerated by Gibbons and Mathon~\cite{gibbonsmathon}\\
Theorem~\ref{linear:designs} & For $k\ge4$, simple unsignable designs at every admissible index $\lambda\le\eta_kv$ divisible by four, at every large order: the linear order is needed for designs & Completion by Glock, K\"uhn, Lo and Osthus~\cite{gklo}\\
Lemma~\ref{repetition} & The parity test holds iff some common odd repetition is signable, with an explicit repetition factor & Doubling~\cite[Lemma~1]{cs}\\
Example~\ref{ex:ten} & A cyclic unsignable simple $2$-$(10,5,4)$ design & Eight unsignable supports at these parameters~\cite{cs}\\
\bottomrule
\end{tabular}
\caption{The results of this paper and the closest earlier work.}\label{tab:new}
\end{table}

\head{Plan}
Section~\ref{sec:parity} sets up signings, the product identity and the parity test. Section~\ref{sec:triples} proves Theorem~\ref{triples}. Section~\ref{sec:obstructions} gives the sunflower and the ring, Section~\ref{sec:completion} completes them, and Section~\ref{sec:main} proves Theorem~\ref{main}. Section~\ref{sec:density} proves Theorem~\ref{density} by prescribing the number of negative products at every pair, and shows that its linear order is needed for families. Section~\ref{sec:lineardesigns} shows that it is needed for simple designs (Theorem~\ref{linear:designs}), by building rings on linearly many points and completing them in layers. Section~\ref{sec:intersections} proves Theorem~\ref{intersections}, and Section~\ref{sec:example} gives two small examples.

\input{core}

\section*{Formal verification}
\input{formal}

\section*{Role of AI}
AI assisted the derivations, the computer verification, the formalization, the literature search and the exposition under the author's direction. The Lean kernel checks the formal proofs; a process-separated AI review compared the formal statements with this paper. Process-separated AI reviews checked the proofs; they are not independent expert peer review, and no independent human expert has examined the proofs. The computer searches were rerun but not independently reimplemented. The release repository records the sources, the reviews and their dispositions.

\section*{Release history}
{\sloppy Version 1.0.0 was released publicly at {\def\UrlBreaks{\do\/\do-}\url{https://github.com/jeff-kline/signable-block-designs}} on January 4, 2027, at 22:20 UTC, and its DOI, \href{https://doi.org/10.5281/zenodo.25967112}{doi:10.5281/zenodo.25967112}, was registered in the same minute. It contains every result and proof stated here. This copy differs from it only in the title block and this section.\par}

\end{document}

%% file: signable-block-designs-v1.0.0/abstract.tex
\begin{abstract}
A block design is signable if each $1$ in its incidence matrix can be replaced by $+1$ or $-1$ so that the columns of any two distinct points are orthogonal; the signed matrix is then a Bhaskar Rao design over the group of order two. We prove that, for $k\ge3$ and each $\lambda\ge1$, the simple $2$-$(v,k,\lambda)$ designs of all orders $v$ are all signable exactly when $k=3$ and $\lambda$ is divisible by four. For every other block size and index, some simple design fails at every sufficiently large admissible order. De Launey asked in 1992 how to decide whether a given design, rather than some design with given parameters, is signable; this determines when the answer is always yes.

For triples the answer is local: a family of triples in which each pair of points occurs an even number of times is signable exactly when each class of triples linked through shared pairs has a multiple of four members. De Launey proved the twofold case and the necessity for triple systems. For larger blocks, our failures come from two finite configurations that stay unsignable in every completion to a design: a sunflower, that is, $\lambda$ blocks meeting pairwise in the same $k-1$ points, and a ring of blocks. When pairs are covered often, a parity test decides: blocks of size at most $k$ whose pair counts are even and at least $C_k$ times the number of points in the blocks through the pair are signable exactly when they pass it. Hence designs of index divisible by four and at least $C_kv$ are signable, and for $k\ge4$ this linear order cannot be lowered, even for simple designs. Given the parameters, block intersections decide signability for triples but not for larger blocks, even among simple designs for every $k\ge5$. Lean 4 checks the product identity behind the parity obstructions and the necessity half of the triple theorem.
\end{abstract}

%% file: signable-block-designs-v1.0.0/core.tex
\section{Signings, the product identity and the parity test}\label{sec:parity}

Let $V$ be a set of $v$ points. A \emph{family} $\B=(B_t)_{t=1}^b$ is a finite list of subsets of $V$, called block occurrences; equal sets at different indices are different occurrences, and the family is \emph{simple} if its sets are distinct. For an unordered pair $e$ of points let $m_e$ be the number of occurrences containing $e$, and let $P=\{e:m_e>0\}$. Throughout, design parameters $k,\lambda$ are integers with $k\ge3$ and $\lambda\ge1$ unless stated otherwise. A $2$-$(v,k,\lambda)$ \emph{design} has $v\ge k$, every block of size $k$ and $m_e=\lambda$ for every pair. A \emph{partial design} of block size $k$ and index $\lambda$ has all blocks of size $k$ and requires only $m_e\le\lambda$; a pair with $m_e=\lambda$ is \emph{saturated}, and no block added in a completion of index $\lambda$ can contain it. Counting the pairs through a point and then all pairs gives the replication number and the number of blocks,
\[
r=\frac{\lambda(v-1)}{k-1},\qquad b=\frac{vr}{k},
\]
and $v$ is \emph{admissible} for $(k,\lambda)$ if both are integers. An \emph{embedding} of one family in another is an injection of points and of occurrences that preserves each occurrence as a set.

A \emph{flag} is a pair $(t,i)$ with $i\in B_t$. A \emph{signing} assigns a sign $\sigma_{ti}\in\{\pm1\}$ to each flag so that for every pair $e=ij\in P$
\[
\sum_{t:\,e\subseteq B_t}\sigma_{ti}\sigma_{tj}=0,
\]
that is, exactly $m_e/2$ of the occurrences of $e$ have \emph{negative product} $\sigma_{ti}\sigma_{tj}=-1$. This is orthogonality of the signed point columns. An odd multiplicity anywhere rules out a signing. Negating all signs of one block, or all signs of one point, maps signings to signings.

\begin{lemma}[Product identity]\label{product}
Let $H\subseteq P$ and assign a sign $\sigma_{ti}$ to every flag. For a block $B_t$ let $\deg_t(i)$ be the degree of $i$ in the graph $H[B_t]$ of pairs of $H$ inside $B_t$. Then
\[
\prod_{t=1}^{b}\ \prod_{i\in B_t}\sigma_{ti}^{\deg_t(i)}\;=\;\prod_{t=1}^b\ \prod_{ij\in H[B_t]}\sigma_{ti}\sigma_{tj}\;=\;(-1)^{\sum_{e\in H}m_e/2}.
\]
The first equality holds for every assignment; the second holds when every pair of $H$ is balanced. In particular, if every pair of $H$ is balanced and $H$ induces even degrees in every block, then $\sum_{e\in H}m_e/2$ is even.
\end{lemma}

\begin{proof}
The first equality holds block by block, since each pair of $H[B_t]$ contributes one factor at each end. For the second, exchange the products: the occurrences of a fixed $e\in H$ contribute $m_e/2$ factors $-1$ and $m_e/2$ factors $+1$. If all degrees are even each block contributes $1$.
\end{proof}

For $S\subseteq B$ let $\delta_B(S)\in\F_2^P$ be the indicator of the pairs of $B$ with exactly one end in $S$; it records the negative products of the block $B$ signed $-1$ on $S$ and $+1$ elsewhere. The \emph{block stars} are $s_{B,i}=\delta_B(\{i\})$ for $i\in B$, and $L$ is their span over $\F_2$. Since $\delta_B(S)=\sum_{i\in S}s_{B,i}$, the negative products of any sign pattern reduce modulo two to a vector of $L$. For a family with even multiplicities the \emph{parity test} is
\[
T=(m_e/2\bmod 2)_{e\in P}\in L.
\]
It is necessary for a signing. Conversely, if $T\in L$, write $T$ as a sum of stars, choose a flag for each star used, and negate exactly those flags of the all-positive assignment, reducing repeated choices modulo two; this gives one sign pattern per occurrence whose negative products have the parities $T$. In integer identities we use $\delta_B(S)$ also for the $0/1$ indicator before reduction. Because the inner product of a graph $H\subseteq P$ with the star $s_{B,i}$ is the degree of $i$ in $H[B]$ modulo two, $L^\perp$ consists of the graphs inducing even degrees in every block, and the parity test is equivalent to the conclusion of Lemma~\ref{product} for all such $H$. De Launey's product equations~\cite[(3.2)]{dl} for designs of even index are the same constraints written multiplicatively; we use them for arbitrary multiplicities.

\begin{corollary}[Triangle lemma]\label{triangle}
Suppose three points $x,y,z$ have the property that every block containing two of them contains all three, and that they lie together in $m\equiv2\pmod4$ blocks. Then the family has no signing.
\end{corollary}

\begin{proof}
Take $H=\{xy,yz,xz\}$. Every block meets $H$ in the empty graph or a triangle, so all degrees are even, while $\sum_{e\in H}m_e/2=3m/2$ is odd.
\end{proof}

With $m=2$ this says that two blocks sharing three points cannot both occur in a signable design of index two.

\section{Triples}\label{sec:triples}

\begin{proof}[Proof of Theorem~\ref{triples}]
All occurrences of a pair lie in one shared-pair component, so a component of $d$ triples must carry $3d/2$ negative products. The three products of a triangle multiply to $1$, so each triple carries zero or two of them. Hence $3d/2$ is even and $4\mid d$.

For sufficiency, for each pair $e$ independently partition its $m_e$ occurrences into unordered pairs, called matches. Form a multigraph $\Gamma$ with a vertex for each triple occurrence and an edge for each match, labelled by its point pair. It is cubic and has no loops. For any set $U$ of vertices, add the boundaries of the triangles in $U$ as vectors in the edge space of the complete graph on $V$, over $\F_2$. The edges of $\Gamma$ inside $U$ cancel in pairs, leaving the sum of the labels of the edges of $\Gamma$ that leave $U$. The result has even degree at every point, so a single label is impossible: no cut of $\Gamma$ has size one, and $\Gamma$ has no bridge.

If two components of $\Gamma$ contain edges with the same label, delete one such edge from each and match the four ends across. Both components stay connected after the deletions, having no bridges, and now merge. The result is again a pairing of the same kind, so it again has no bridge. When no merge is possible, all edges with a given label lie in one component, and since every edge joins two triples that share its label, the components of $\Gamma$ are exactly the shared-pair components.

A connected multigraph has an orientation in which every indegree is even if and only if its number of edges is even. Necessity is the sum of indegrees. For sufficiency choose a spanning tree, orient the other edges arbitrarily, and process the nonroot vertices from the leaves upward: direct the tree edge between a vertex and its parent into the vertex if its current indegree is odd, and toward the parent otherwise. The root's indegree is then even by the total. Each component of $\Gamma$ has $3d/2$ edges, an even number by hypothesis. Orient each component in this way and, for each match, give the occurrence at the head a negative product on its label and the one at the tail a positive product. Every pair is then balanced. Each triple has negative products on an even number of its three pairs, namely its indegree, so its three products multiply to $1$; choosing one sign in the triple freely, the other two are determined and realize the three products.
\end{proof}

\begin{remark}\label{rem:ko}
Sufficiency also follows from a parity-factor theorem. In the bipartite graph joining each pair $e\in P$ to the triples containing it, the pair vertices have degree $m_e$ and the triple vertices degree $3$. A subgraph in which each pair vertex has degree $m_e/2$ and each triple vertex has degree $0$ or $2$ selects the negative products of a signing. Components of this graph correspond to shared-pair components, and no cut has a single edge: for either side of a cut, add the boundaries of the triples on that side together with $m_e$ copies of each pair $e$ on that side; the copies vanish modulo two since $m_e$ is even, internal incidences cancel, and the crossing labels that remain form a graph with even degrees, so there cannot be just one. The parity-factor criterion of Kim and O~\cite[Theorem~1.2(a)(i)]{ko}, which follows Kano's factor theorem and a reduction discussed there on p.~2, applies componentwise with $h=2$ and $\theta=1/2$: set $g=f=m_e/2$ at pair vertices and $(g,f)=(0,2)$ at triples. On a component with $d$ triples, $\sum f=3d/2+2d$ is even when $4\mid d$, and the factor selects the negative products of a signing, which lift to signs as in the proof above.
\end{remark}

\begin{corollary}\label{cor:triples}
Every triple system of index divisible by four is signable, repeated blocks allowed.
\end{corollary}

\begin{proof}
A shared-pair component of $d$ triples contains, with each of its pairs, all $\lambda$ occurrences of that pair. So $3d$ is $\lambda$ times its number of distinct pairs, and $4\mid\lambda$ gives $4\mid d$, as $3$ is odd.
\end{proof}

The proof also counts signings. Write $m_e=2t_e$. For a pairing $\pi$ (one partition into matches for each pair) let $\Gamma_\pi$ be its multigraph and $c(\pi)$ its number of components.

\begin{proposition}\label{count}
For a family of $b$ triples with even multiplicities, the number of signings up to negating whole blocks is
\[
Z=\frac{1}{\prod_{e\in P}t_e!}\sum_{\pi}2^{\,b/2+c(\pi)},
\]
where the sum runs over the pairings $\pi$ for which every component of $\Gamma_\pi$ has a number of vertices divisible by four. Without the quotient by block negations, multiply by $2^b$.
\end{proposition}

The condition is on the components of $\Gamma_\pi$, which may be finer than the shared-pair components.

\begin{proof}
For an eligible pairing, the orientations with all indegrees even are determined by the $3b/2-b+c(\pi)$ edges outside a spanning forest, and each gives, by the proof above, one signing up to block negations. Conversely, a signing and a bijection, at each pair $e$, between its $t_e$ positive and $t_e$ negative occurrences determine the pairing and the orientation; there are $\prod_e t_e!$ such bijections, and every pairing obtained is eligible: in each component of $\Gamma_\pi$ all indegrees are even, so its number of edges $3d/2$ is even and $4\mid d$.
\end{proof}

\section{Two obstructions for larger blocks}\label{sec:obstructions}

The first obstruction is a sunflower in the sense recalled in the introduction: blocks that pairwise meet in the same core of $k-1$ points, with one further point each.

\begin{lemma}[Sunflower]\label{sunflower}
Let $k\ge4$ and take $\lambda$ blocks $C\cup\{x_i\}$, $1\le i\le\lambda$, where $\abs C=k-1$ and the $x_i$ are distinct points outside $C$. Signs on these blocks can be chosen to balance every pair inside $C$ if and only if there are $k-1$ mutually orthogonal vectors in $\{\pm1\}^\lambda$. Such vectors do not exist when $\lambda<k-1$ or $\lambda\equiv2\pmod4$.
\end{lemma}

\begin{proof}
Each pair inside $C$ occurs in exactly the $\lambda$ blocks. Reading the signs of a core point across the $\lambda$ blocks gives a vector in $\{\pm1\}^\lambda$, and balance at a core pair is orthogonality of the two vectors. Conversely, any $k-1$ orthogonal vectors can be written on the core, with arbitrary signs on the petals $x_i$. Orthogonal nonzero vectors are linearly independent, so $\lambda\ge k-1$. If $k-1\ge3$, negate blocks so that the first vector is all $+1$; any two of the remaining vectors are then balanced and agree in half of the $\lambda$ positions, so each of the four joint sign patterns of these two vectors occurs $\lambda/4$ times, and $4\mid\lambda$.
\end{proof}

In a partial design of index $\lambda$ the core pairs are saturated, so the sunflower, and its failure, persist in every completion. For $4\mid\lambda\ge k-1$ the condition asks for a partial Hadamard matrix, and it says nothing about extending the signs to a completion.

\begin{lemma}[Ring]\label{ring}
Let $k\ge4$ and let $m\ge4$ be divisible by four. There is a finite simple partial design of block size $k$ and index $m$ that has no sign assignment balancing all of its saturated pairs.
\end{lemma}

\begin{proof}
We build the design for $k=4$ and then pad every block with $k-4$ new points of its own, which changes no saturated pair and creates only pairs of multiplicity one.

\emph{Ring.} On distinct points $a,b,u_0,\dots,u_{m-1}$ take the blocks $B_i=\{a,b,u_i,u_{i+1}\}$, $i\in\Z_m$.

\emph{Grids.} For each $i$ take a complete bipartite graph between a left set $\mathcal L_i$ of $m+1$ points, containing $a$, $b$ and three further points $c,d,e$, and a right set $\mathcal R_i$ of $m$ points, containing $u=u_i$ and two further points $x,y$. All points other than $a,b,u_i$ are new and used only in this grid. A \emph{rectangle} $(pq,rs)$, with $pq$ a left pair and $rs$ a right pair, is the block $\{p,q,r,s\}$; it covers the four cross pairs $pr,ps,qr,qs$. We choose rectangles as follows.
\begin{enumerate}
\item From the complete graph on $\mathcal L_i$ delete $ab,ad,ce$ and double $ac,bd,ae$. Both operations touch the same vertices with the same multiplicities, so the resulting multigraph $\Lambda$ is still $m$-regular and has $\binom{m+1}2$ edges. The edge $cd$ is single.
\item Partition the complete graph on $\mathcal R_i$ into $m-1$ perfect matchings: on $\{\infty\}\cup\Z_{m-1}$, matching $s$ pairs $\infty$ with $s$ and $s+j$ with $s-j$ for $1\le j\le(m-2)/2$. Let $U,V,W$ be the matchings containing $ux,uy,xy$; they are distinct, since these edges pairwise meet.
\item Assign to each edge of $\Lambda$ one matching: the two copies of each doubled edge get $U$ and $V$, the edge $cd$ gets $W$, and every other edge gets any matching with remaining capacity, where each matching may be used $m$ times except $W$, which may be used $m-1$ times. The initial loads are $3,3,1$, and $m(m-1)-1\ge\binom{m+1}2$ for $m\ge4$, so this is possible.
\item For each edge $pq$ of $\Lambda$ with matching $M$ take the rectangles $(pq,rs)$ for $rs\in M$. The two copies of a doubled edge use different matchings, so no rectangle repeats. Each left point lies on $m$ edges of $\Lambda$, each of which covers each right point once, so every cross pair is covered $m$ times.
\item Remove the five rectangles marked $+$ and add the four marked $-$:
\[
\begin{array}{c|ccc}
 & ux&uy&xy\\\hline
ac&+&+&-\\
bd&+&+&-\\
cd&-&-&+
\end{array}
\]
By the assignment, exactly the cells marked $+$ were present. Writing a pair as the sum of its two unit vectors, the net loss on cross pairs is $(ac+bd-cd)\otimes(ux+uy-xy)=(a+b)\otimes2u$.
\end{enumerate}

\emph{Multiplicities.} The left pair $ab$ lies only in the $m$ ring blocks. Other left pairs have $0$, $m/2$ or $m$ occurrences before the switch, the switch changes $ac$ and $bd$ by $-1$ and $cd$ by $+1$, and $cd$ ends at $m/2+1\le m$. A right pair starts with the load of its matching; the switch changes $ux,uy$ by $-1$ and $xy$ by $+1$, and the reserved capacity of $W$ keeps $xy$ at most $m$. Cross pairs other than $au_i,bu_i$ lie in $m$ rectangles; $au_i$ and $bu_i$ lie in $m-2$ rectangles and in the ring blocks $B_{i-1},B_i$. Two grids share only $a$ and $b$, and a grid meets the ring in $a,b,u_i$. Each pair $u_iu_{i+1}$ occurs once, since $m\ge4$, and every other pair does not occur. The ring blocks are distinct, and rectangles have private points and stay distinct after the switch. So the family is simple with maximum multiplicity $m$, and its saturated pairs include $ab$ and all cross pairs of every grid. Each grid has $\binom{m+1}2\frac m2-1$ rectangles, $19$ when $m=4$.

\emph{No balance.} Suppose the saturated pairs balance. Fix $i$ and apply Lemma~\ref{product}, in the form of its first equality, to the set $H$ of cross pairs of grid $i$. Each cross pair contributes $(-1)^{m/2}=1$. Each rectangle contains a $4$-cycle of $H$ and contributes $1$. Outside the grid, $H$ meets only $B_{i-1}$ and $B_i$, in the path $a,u_i,b$, so the middle sign appears twice. Writing $p_j=\sigma_{B_j,a}\sigma_{B_j,b}$ we get $p_{i-1}p_i=1$. Hence all $p_j$ are equal, and the $m$ products at the saturated pair $ab$ cannot cancel.
\end{proof}

\section{Completion to simple designs}\label{sec:completion}

\begin{proposition}\label{completion}
Let $k\ge3$ and $\lambda\ge1$. Every finite simple partial design of block size $k$ and index $\lambda$ embeds in simple $2$-$(v,k,\lambda)$ designs for infinitely many $v$.
\end{proposition}

\begin{proof}
If there are no blocks, take simple designs of arbitrarily large admissible orders at least $\abs V$ from Hartmann~\cite[Corollary~19]{hartmann}, as below, and inject $V$ arbitrarily. Otherwise apply Colbourn, Hamm, Lindner and Rodger~\cite[Corollary~3.3]{chlr} to the partial design on the union of its blocks: it embeds in a finite $2$-$(n,k,\lambda)$ design, possibly with repeated blocks, and $n\ge k$ since it contains a block. The points of $V$ in no block are added in the last step of the proof.

Choose a prime $p\nmid k(k-1)$, let $d$ be its order modulo $k(k-1)$, and take $g=p^{jd}\equiv1\pmod{k(k-1)}$ with $j$ so large that $g\ge k$, $g^{k-2}\ge\lambda$, $g$ lies beyond the finitely many exceptions in Hartmann's theorem below, and the $n(g-1)$ points other than the distinguished ones can receive the points of $V$ in no block. Replace each point by a group of $g$ points indexed by $\F_g$, with a distinguished point $0$.

For each set $A$ of $k$ points that is a block of the intermediate design, order its $k$ groups once, choose distinct $t_1,\dots,t_k\in\F_g$ and let
\[
U_A=\{(x+t_1y,\dots,x+t_ky):x,y\in\F_g\}\le\F_g^k.
\]
Projection to any two coordinates is a bijection on $U_A$ and on each of its $g^{k-2}$ cosets, because the slopes differ. The block $A$ occurs at most $\lambda$ times, since each occurrence contains a fixed pair of its points. Give its occurrences distinct cosets, giving $U_A$ itself to the occurrence prescribed by the partial design, if any; as the partial design is simple there is at most one. Each tuple of an assigned coset gives a block, taking the indicated point of each group. Two points in different groups lie together in exactly one such block for each occurrence containing their groups, hence in $\lambda$ blocks. Blocks from different sets $A$, or from different cosets, are different, and every prescribed block appears on the points $0$.

Finally fill each group with a simple $2$-$(g,k,\lambda)$ design. Hartmann~\cite[Corollary~19]{hartmann} gives even a supersimple design, in which two blocks meet in at most two points, for almost every $g$ with $k-1\mid\lambda(g-1)$ and $k(k-1)\mid\lambda g(g-1)$, and our congruence ensures both; ``almost every'' means all but finitely many~\cite[p.~13 and Corollary~19]{hartmann}. These blocks cover only pairs within a group. Map the points of $V$ in blocks to the distinguished points of their groups and the other points of $V$ injectively to undistinguished points. The result is a simple $2$-$(ng,k,\lambda)$ design containing the partial design.
\end{proof}

\begin{lemma}[Cyclic triples]\label{cyclic}
Let $\lambda\equiv2\pmod4$ and let $g\ge\lambda$ be odd. On three disjoint copies of $\Z_g$ the triples $\{(1,i),(2,j),(3,i+j+s)\}$, $i,j\in\Z_g$, $0\le s<\lambda$, form a simple partial triple system of index $\lambda$ with every pair between different copies saturated, and no triple system of index $\lambda$ containing it is signable.
\end{lemma}

\begin{proof}
For fixed $s$ any two coordinates determine the third, so each cross pair lies in one triple for each $s$, that is, in $\lambda$ triples. The first two coordinates determine $i,j$ and then the third determines $s$ in its range, so no triple repeats. No triple added in a completion can share a pair with these, so they form shared-pair components of the completed system, with $\lambda g^2\equiv2\pmod4$ triples in total. Some component has a number of triples not divisible by four, and Theorem~\ref{triples} applies.
\end{proof}

\begin{remark}\label{rem:alllarge}
Every fixed partial design as in Proposition~\ref{completion} embeds in a simple $2$-$(v,k,\lambda)$ design for every sufficiently large admissible $v$, with a threshold that may depend on the partial design. Fix one completion, a simple design on $w$ points, and let $G$ be the complete graph on $v$ points with the edges inside a fixed $w$-set removed. The degrees of $\lambda G$ are divisible by $k-1$ and its number of edges by $\binom k2$, as the difference of two admissible complete multigraphs. For large $v$ the graph $G$ is $(c,h,1)$-typical in the sense of Glock, K\"uhn, Lo and Osthus, with $p=1$, a fixed $c>0$ small enough for their Theorem~1.1 and its fixed $h$: common neighbourhoods of at most $h$ vertices have size between $v-w-h$ and $v$. Their Theorem~1.1~\cite{gklo}, with uniformity two, $F=K_k$ and fixed multiplicity $\lambda\le\gamma v$, covers each edge of $G$ exactly $\lambda$ times by distinct copies of $K_k$, each using at most one old point. Adding the fixed design gives a simple design on $v$ points.
\end{remark}

\section{Proof of \texorpdfstring{Theorem~\ref{main}}{Theorem 1}}\label{sec:main}

Corollary~\ref{cor:triples} gives the positive case, with or without repeated blocks. For odd $\lambda$ see case~1 below. In every other case we give a finite simple partial design of index $\lambda$ whose saturated pairs cannot be balanced; by Proposition~\ref{completion} it embeds in simple designs at infinitely many orders, and by Remark~\ref{rem:alllarge} at every sufficiently large admissible order. No new block contains a pair that was saturated in the partial design, so no completion is signable.
\begin{enumerate}
\item If $\lambda$ is odd, no pair can balance, so no $2$-$(v,k,\lambda)$ design is signable. Simple designs exist at all but finitely many admissible orders by Hartmann~\cite[Corollary~19]{hartmann}, and there are infinitely many admissible orders, for example every $v\equiv1\pmod{k(k-1)}$.
\item If $k=3$ and $\lambda\equiv2\pmod4$, take the family of Lemma~\ref{cyclic}.
\item If $k\ge4$, $\lambda$ is even, and either $\lambda\equiv2\pmod4$ or $\lambda<k-1$, take the sunflower of Lemma~\ref{sunflower}. Its core pairs have multiplicity $\lambda$ and every other pair multiplicity at most one.
\item If $k\ge4$, $4\mid\lambda$ and $\lambda\ge k-1$, take the ring of Lemma~\ref{ring} with $m=\lambda$; here $\lambda\ge4$.
\end{enumerate}
These cases cover every pair $(k,\lambda)$ other than $k=3$, $4\mid\lambda$. \qed

\input{density}

\input{lineardesigns}

\section{Block intersections}\label{sec:intersections}

Odd repetition preserves the parity target, the star span and every $d_e$, and multiplies every $m_e$. So Theorem~\ref{density} already shows that a family with even pair counts passes the parity test exactly when some common odd repetition is signable. The following lemma gives an elementary proof with an explicit repetition factor.

\begin{lemma}[Repetition]\label{repetition}
For a finite family of $k$-sets with even pair multiplicities the following are equivalent.
\begin{enumerate}
\item The family passes the parity test.
\item For some odd $t$, the family with every occurrence repeated $t$ times is signable.
\item With $c=\lceil\binom k2/4\rceil$ and $q$ the least power of two with $q/2\ge\max(2,k-2)$, the family with every occurrence repeated $1+cq$ times is signable.
\end{enumerate}
Under these conditions every repetition factor at least $(q-1)(1+cq)$ gives a signable family.
\end{lemma}

\begin{proof}
Odd repetition preserves the target $T$ and the star span, so (2) implies (1), and (3) implies (2). Assume (1), and choose one sign pattern per occurrence whose negative products have the parities $T$. If $a_e$ is the number of negative products at $e$, then $m_e/2-a_e$ is even, and we make $\abs{m_e/2-a_e}/2\le\lfloor m_e/4\rfloor$ requests at $e$, each to change the count by two in the required direction. Assign each request to an occurrence containing $e$, at most $c$ requests to each occurrence: for a set $S$ of pairs the requests number at most $\sum_{e\in S}m_e/4\le\binom k2\abs{\Gamma(S)}/4$, where $\Gamma(S)$ is the set of occurrences meeting $S$ in a pair, so Hall's condition holds with $c$ slots per occurrence.

Append to every occurrence $c$ batches of $q$ sign patterns, serving at most one request per batch. For a request at $ij$, give the $k$ points distinct labels in $\F_2^{\log_2q}$ whose first coordinate is $1$ exactly at $i$ and $j$; each half has $q/2$ labels, enough. For each linear form $f$ on $\F_2^{\log_2q}$ take the pattern with sign $(-1)^{f(z)}$ at the point labelled $z$. Each pair has distinct labels and so disagrees in exactly half of the $q$ patterns; an unused batch uses any distinct labels. For an increase, the zero form and the first coordinate give the cuts $\varnothing$ and $\{i,j\}$; replace them by $\{i\}$ and $\{j\}$. The identity
\[
\delta_B(\{i\})+\delta_B(\{j\})-\delta_B(\{i,j\})-\delta_B(\varnothing)=2\,\mathbf e_{ij}
\]
over the integers shows that this adds two at $ij$ and changes nothing else. For a decrease, first negate $i$ throughout the batch, which keeps the batch balanced and turns those two patterns into the cuts $\{i\}$ and $\{j\}$, then replace them by $\varnothing$ and $\{i,j\}$. The batches contribute $cq\,m_e/2$ negative products at $e$ plus the requested corrections, and the total is $(1+cq)m_e/2$.

For the last claim, $t=1+cq$ is odd, so $\gcd(t,q)=1$. Every $n\ge(q-1)t$ has the form $at+bq$ with $0\le a<q$ and $b\ge0$; stack $a$ copies of the signed $t$-fold family and $b$ balanced batches of $q$ patterns at each occurrence.
\end{proof}

For a family, let $G_j$ be the graph on the occurrences joining two occurrences that meet in exactly $j$ points. The off-diagonal entries of the Gram matrix $XX^{\mathsf T}$ of the incidence matrix $X$, with rows indexed by occurrences, are the intersection sizes, so families with the same ordered Gram matrix have the same graphs $G_j$.

\begin{proof}[Proof of Theorem~\ref{intersections} for triples]
At odd index no design is signable. At even index, Theorem~\ref{triples} uses only the components of $G_2\cup G_3$, and their sizes can be read from $G_2$ and $\lambda$. Equal triples with a neighbour in $G_2$ outside their class are connected through it. Every block through a pair of a triple isolated in $G_2$ is a copy of that triple, so its class in $G_2\cup G_3$ has exactly $\lambda$ members. Test the nontrivial components of $G_2$ for divisibility by four and, if there are isolated triples, test $4\mid\lambda$.
\end{proof}

\subsection*{Block size four}

On the points $0,\dots,9$ call $0123$ the \emph{strip}. Each of the designs $D$ and $E$ below has $15$ blocks: in each of the first six rows, the strip pair is joined with each of the two listed outside pairs separately, and the last row lists three whole blocks.
\begin{center}\small
\begin{tabular}{ccc}
\toprule
Strip pair & $D$ & $E$\\
\midrule
$01$ & $68$, $79$ & $68$, $79$\\
$02$ & $48$, $59$ & $47$, $56$\\
$03$ & $46$, $57$ & $49$, $58$\\
$12$ & $47$, $56$ & $48$, $59$\\
$13$ & $49$, $58$ & $46$, $57$\\
$23$ & $69$, $78$ & $67$, $89$\\
none & $4567$, $4589$, $6789$ & $4569$, $4578$, $6789$\\
\bottomrule
\end{tabular}
\end{center}
Each strip pair occurs twice. At a strip point, the unions of the attachments in its three rows miss, in some order, the pairs $45$, $67$, $89$ of outside points, so each pair of a strip point and an outside point occurs twice. The bottom blocks are the complements, within the six outside points, of the pairs $45,67,89$ for $D$ and $45,69,78$ for $E$; those pairs occur twice in the bottom blocks and the other outside pairs once, and the attachments list the twelve remaining outside pairs once each. So $D$ and $E$ are $2$-$(10,4,2)$ designs.

Let $Y_0=D+2E$, a $2$-$(10,4,6)$ design with $45$ blocks, and let $X_0$ be obtained by replacing each strip pair in a block by its complement in the strip. In matrix terms $X_0=Y_0Q$ with $Q=(\tfrac12J_4-I_4)\oplus I_6$, which is orthogonal and fixes the all-ones vector. So $X_0X_0^{\mathsf T}=Y_0Y_0^{\mathsf T}$ with the blocks in corresponding order, and $X_0$ is again a design, since its point Gram matrix is $Q^{\mathsf T}((r-\lambda)I+\lambda J)Q=(r-\lambda)I+\lambda J$. Let $Y$ and $X$ consist of five copies of $Y_0$ and $X_0$ in the same order: $2$-$(10,4,30)$ designs with $225$ blocks and equal ordered Gram matrices.

\emph{$Y$ fails the parity test.} Let $H$ be the graph with the $21$ edges
\[
01,03,13,\ 05,06,09,15,16,19,36,37,38,39,\ 56,57,58,59,67,69,78,89.
\]
In every block of $Y_0$ it induces an empty graph, a triangle with an isolated point, or a $4$-cycle: the bottom block $6789$ gives a $4$-cycle and the other bottom blocks triangles; the rows $01$ and $23$ give triangles; for the rows $02$ and $12$ the attachments $48,47$ give empty graphs and $59,56$ triangles; for the rows $03$ and $13$ the attachments $46,49$ give triangles and $57,58$ $4$-cycles. All degrees are even, while $\sum_{e\in H}m_e/2=21\cdot15$ is odd.

\emph{$X_0$ passes the parity test.} Let $H$ be a graph, with edge indicators $h_{ij}\in\F_2$, inducing even degrees in every block of $X_0$. Let $R=\{6,7,8,9\}$ and $F=\{67,69,78,89\}$, a $4$-cycle on $R$.
\begin{enumerate}
\item After reflection, the rows $02$ and $12$ both carry the attachments $46,49,57,58$; comparing degrees at each outside point $u$ gives $h_{0u}=h_{1u}$. The rows $03$ and $13$ likewise share $47,48,56,59$.
\item The row $01$ has all its attachments in $F$, and the equation at $u$ in $01uv$ gives $h_{uv}=h_{0u}+h_{1u}=0$ for $uv\in F$. In $6789$ the remaining edges $68$ and $79$ are each alone at their ends, so they vanish too.
\item For $uv\in F$ the block $45uv$ gives $h_{4u}=h_{5u}$ and $h_{4u}+h_{4v}=h_{45}$. Comparing degrees at $4$ in $0246$ and $0249$ gives $h_{46}=h_{49}$, and since $69\in F$, $h_{45}=0$. By connectivity the eight edges between $\{4,5\}$ and $R$ have a common value.
\item For every outside point $u$, its partner in the row $02$ or in the row $03$ lies across the split $\{4,5\}\mid R$; comparing degrees at $u$ gives $h_{2u}=h_{3u}$. So the edges between the strip and the outside contribute an even number, as do the outside edges. Comparing degrees at $2$ in the rows $02$ and $12$ with equal attachments gives $h_{02}=h_{12}$, and at $3$ in the rows $03$ and $13$ gives $h_{03}=h_{13}$.
\item Comparing at $0$ in $0246$ and $0249$ gives $h_{06}=h_{09}$, so the block $0169$ gives $h_{01}=0$. The equations at $0$ along $F$ make $h_{0u}$ constant on $R$; then the equation at $u\in R$ in the row $02$ makes $h_{2u}$ constant on $R$, and the block $2368$ gives $h_{23}=0$.
\end{enumerate}
So the strip edges also contribute an even number, every such $H$ has an even number of edges, and since each pair has $m_e/2=3$, the parity test passes at index six.

\emph{Five copies of $X_0$ are signable.} Choose one sign pattern per occurrence of $X_0$ realizing the parities; each pair then has $1$, $3$ or $5$ negative products. Match the $45$ pairs bijectively to occurrences containing them, by Hall's theorem in the $6$-regular bipartite incidence graph of pairs and blocks. Give each occurrence four further copies, one cut on each, chosen from one of two lists: list I consists of the four singleton cuts, list II of the empty cut and the three cuts of two points against two. Each list gives two negative products at every pair of the block. For the matched pair $ij$ let $a$ be its number of negative products in the chosen patterns of $X_0$. If $a=1$, use list II and replace the empty cut and the cut $\{i,j\}$ by $\{i\}$ and $\{j\}$; if $a=5$, use list I and make the reverse replacement; if $a=3$, use either list unchanged. By the identity in the proof of Lemma~\ref{repetition} the replacement changes only the count at $ij$, by $3-a$. Each pair lies in six occurrences and is matched to one, so it receives $a+12+(3-a)=15$ negative products. So $X$ is signable and $Y$ is not, which proves Theorem~\ref{intersections} for $k=4$.

\subsection*{Block sizes five and more}

Let $k\ge5$, and put $v=3k-2$ if $k\equiv1\pmod4$ and $v=3k$ otherwise. Let $A=\{a_0,a_1,a_2\}$ and $B=\{b_0,b_1,b_2\}$ be disjoint triples of points, $x,y$ two further points, and $W$ the remaining $v-8\ge k$ points, the \emph{pool}. With $z=\one_A-\one_B$, the matrix $Q=I-\frac13zz^{\mathsf T}$ is orthogonal and fixes $\one$; it fixes every row meeting $A$ and $B$ equally and exchanges $A$ and $B$ in every row containing one of them entirely and no point of the other. Only these row types occur below, so $X=YQ$ is again a $0/1$ matrix with the same row sizes, the same ordered block Gram matrix and, for a design $Y$, the same point Gram matrix.

\emph{A rational design.} Normalize the index to one and put
\[
R=\frac{v-1}{k-1},\quad D=\frac{4-R}3,\quad S=1-D,\quad L_0=1-\frac{4D}3,\quad p=\frac15,\quad M=\frac{vR}k.
\]
A \emph{type} $T$ specifies the part of a block outside $W$; each choice in the table below receives the listed mass $\mu_T$, spread uniformly over all ways of adding $s_T=k-\abs T$ pool points. Here $j\in\{0,1,2\}$, $u\in\{x,y\}$, and juxtaposition is union.
\begin{center}\small
\begin{tabular}{ll}
\toprule
Type $T$ & Mass of each choice\\
\midrule
$Axy$; $A$ & $p$; $S-p$\\
$Bu$; $B$ & $p$; $S-2p$\\
two points of $A$ and two of $B$ & $D/3$\\
$a_0b_jxy$; $a_0b_j$ & $(1-p)/3$; $L_0-(1-p)/3$\\
$a_ib_ju$; $a_ib_j$, for $i=1,2$ & $(1-p)/3$; $L_0-2(1-p)/3$\\
$u$ & $R-3+p$\\
$\varnothing$ & $M-13+17D-2p$\\
\bottomrule
\end{tabular}
\end{center}
If $k\equiv1\pmod4$ then $R=3$ and $M=9-6/k$ with $k$ odd; otherwise $R=3+2/(k-1)$ with $4\nmid k-1$ and $M=3R$. So every mass has an odd denominator. Also $1/5\le D\le1/3$, $S\ge2/3$ and $L_0\ge5/9>2(1-p)/3$, and the last mass is $5/3-6/k-2p\ge1/15$ in the first case and $8D-1-2p\ge1/5$ in the second. So every mass is positive.

Pairs inside $A$ or inside $B$ receive $S+D=1$; each pair $a_ib_j$ receives $L_0+4D/3=1$; each of $x,y$ meets each point of $A\cup B$ with mass $p+3(1-p)/3=1$, and $xy$ receives $1$ from $Axy$ and the three types $a_0b_jxy$. A point of $A\cup B$ has replication $S+2D+3L_0=R$ and each of $x,y$ has $2p+3(1-p)+R-3+p=R$. The total mass is $2S+3D+9L_0+2(R-3+p)+M-13+17D-2p=M$. By symmetry each pool point has replication $(kM-8R)/\abs W=R$. At a special point the pair counts to the pool sum to $(k-1)R-7=\abs W$, so each is one; at a pool point the counts to other pool points sum to $(k-1)R-8=\abs W-1$, so each is one.

\emph{Integral multiplicities.} Uniform spreading may create even denominators, so we first build an integer combination of allowed blocks, with negative coefficients allowed, of index $N$. Let $N$ be three times an odd common denominator of all $\mu_T$, $R$ and $M$, put $n_T=N\mu_T$, and let $t=(NR-4N-n_\varnothing)/3$, an integer. For each $w\in W$ prescribe integers $c_{Tw}$, the signed number of blocks of type $T$ through $w$. For every $w$ but one, give the types $A$ and $B$ the value $N-3t$, each of the nine plain types $a_ib_j$ the value $t$, each of the types $x$ and $y$ the value $N$, the type $\varnothing$ the value $n_\varnothing$, and all other types zero. The sum is $4N+3t+n_\varnothing=NR$, and each special point has mixed count $N$ at $w$; for a point of $A\cup B$ this is $N-3t+3t$. At the last pool point use the residuals, so that each type has total $s_Tn_T$. The rational solution scaled by $N$ has the same type totals, replications and mixed counts, so subtracting shows that the last column also has the required counts.

For $s_T=0$ all these counts are zero, and for $s_T=\abs W$, which happens only for the empty type at $k=5$, they all equal $n_T$; in both cases take $n_T$ copies of the unique filling. Otherwise start with $n_T$ copies of one block of type $T$. For distinct pool points $w,w'$ choose $s_T-1$ further pool points avoiding both; adding the block with $w$ and subtracting the one with $w'$ on this common set moves one unit from $w'$ to $w$ without changing the type total. Since the discrepancies sum to zero, such moves realize the prescribed integers.

The remaining error on pool pairs, target minus actual, has zero weighted degree at every pool point by the replication and mixed counts, and such an integer vector is a sum of alternating $4$-cycles. Fix distinct anchors $\alpha,\beta\in W$. Remove each edge $uv$ avoiding the anchors by subtracting its coefficient times $\mathbf e_{uv}+\mathbf e_{\alpha\beta}-\mathbf e_{u\alpha}-\mathbf e_{v\beta}$. The remaining edges at each $u$ are the spokes $u\alpha$, $u\beta$, with opposite weights $d_u,-d_u$; the equations at the anchors give weight zero on $\alpha\beta$ and $\sum_ud_u=0$. Fix one nonanchor $u_0$ and, for each other nonanchor $u$, use $d_u$ times $\mathbf e_{u\alpha}-\mathbf e_{u\beta}-\mathbf e_{u_0\alpha}+\mathbf e_{u_0\beta}$. Realize each alternating $4$-cycle with plain blocks of one type $a_ib_j$, adding to each edge, with its sign, the two points $a_i,b_j$ and the same $k-4$ spare pool points; there are enough since $\abs W\ge k$. All contributions at these common points cancel, and type totals do not change.

This gives an integer combination of index $N$. Clearing the denominators of the positive rational solution and multiplying by four gives a design on the allowed blocks, every allowed block with positive multiplicity, of index divisible by four. Adding enough copies of it to twice the integer combination gives a design $Y$, with repeated blocks, in which every allowed block occurs and whose index $\lambda_0$ is $2\pmod4$.

\emph{$Y$ fails the parity test.} By the table, every block of $Y$ containing two of $a_0,x,y$ contains all three, and $3\lambda_0/2$ is odd; Corollary~\ref{triangle} applies, and it applies to every odd repetition of $Y$.

\emph{$X$ passes the parity test.} Let $H$ induce even degrees in every block of $X$, with edge bits in $\F_2$. In $X$ every filling of the image under $Q$ of each listed type occurs. In a block of type $x$ fix a pool point $w$ and compare two fillings containing $w$ that differ by replacing one other pool point by a pool point outside the filling; this is possible since $\abs W\ge k$. The equation at $w$ shows that all edges from $w$ to the rest of the pool have the same bit, and by symmetry all pool edges have a common bit $h$. Blocks inside the pool give $(k-1)h=0$, and the types $x$ and $y$ give $h_{wx}=h_{wy}=(k-2)h=h$.

In plain blocks of type $a_ib_j$, comparing degrees at a special point under exchanges of one pool point makes its edges to the pool constant. At a pool point the constants for $a_i$ and $b_j$ sum to $(k-3)h=0$, so all six constants agree, say at $d$. A plain block of type $A$, with $k-3$ pool points, gives $3d=(k-4)h=h$ at a pool point, so $d=h$. At $a_i$ in a plain block $a_ib_j$ the cross edge is $(k-2)h=h$, and in a block with two points of each triple the two cross edges and the $k-4$ pool edges force the edge inside each triple to be $(k-2)h=h$.

The reflected blocks of type $Bu$ have type $Au$. At each point of $A$ its edge to $u$ is $h$, since its other $k-2$ edges have bit $h$. In $a_1b_ju$ the equation at $b_j$ gives $h_{b_ju}=h$. Finally a block of type $Bxy$, the reflection of type $Axy$, gives $h_{xy}=h$ at $x$. So $H$ is empty or complete. For even $k$, $(k-1)h=0$ forces $h=0$. For odd $k$ both choices of $v$ give $v\equiv1\pmod4$, so the complete graph has $\binom v2$ edges, an even number. In both cases the parity test passes on $X$.

By Lemma~\ref{repetition} some odd repetition of $X$ is signable. Repeat $Y$ equally often; it still fails, and the ordered block Gram matrices still agree. Further odd multiples give infinitely many such indices. \qed

\input{simplepairs}

Let $W$ be the signed $22\times11$ matrix below, with dots for zeros, let $X=\abs W$ entrywise, and let $Y=X\bigl((\tfrac12J_4-I_4)\oplus I_7\bigr)$.
\begin{center}\footnotesize\ttfamily
\begin{tabular}{ll}
+++++......  & .+.+.-.+.-.\\
....+..++++  & .+.-....-++\\
....+++..-+  & +.-.-...++.\\
....+-+--..  & +.+..+..-+.\\
..+--.+..-.  & +.-...++..-\\
..++.+-...-  & .++.--.+...\\
..+-...-+.-  & .+-..+..-.-\\
++..-..-..+  & .+-...--.-.\\
+-...--.-..  & +..-+-....-\\
+-....-..-+  & +..-.+.+.-.\\
.+.-+.-.+..  & +..+..+-+..
\end{tabular}
\end{center}
The first column lists rows $1$--$11$ and the second rows $12$--$22$. Each row of $X$ has weight zero, two or four in the first four positions, so the reflection fixes the rows of weight zero or four there and complements the pairs, preserving all intersections. Both $X$ and $Y$ consist of $22$ distinct rows of weight five with point Gram matrix $6I+4J$, so they are simple $2$-$(11,5,4)$ designs, and $XX^{\mathsf T}=YY^{\mathsf T}$. The signed matrix $W$ satisfies $W^{\mathsf T}W=10I$, so $X$ is signable.

A computer search shows that $Y$ is not. The point--block incidence graph is connected, because every pair of points occurs. Normalize by block and point negations, propagated from a root, so that the flags of a spanning tree carry $+1$; a negation preserving this normalization is constant along every tree edge and so acts trivially, which leaves exactly one representative of each class. With a binary variable for each flag, balance at a pair with four common blocks, whose four products have binary values $a,b,c,d$, is the pair of conditions $a+b+c+d=0$ and $(a+b,a+c)\neq(0,0)$ over $\F_2$: the first allows zero, two or four negative products, and under it the second excludes exactly the case of four equal products. Gaussian elimination of the linear conditions leaves $26$ free bits for $X$ and $25$ for $Y$. The program fixes the high free bits in turn, evaluates all assignments of the low $18$ bits in parallel and intersects the surviving sets over all pairs; it finds $2$ classes of signings of $X$ and none of $Y$. The search was run by the program in the release repository, which also checks the stated Gram matrices.

\section{A small example}\label{sec:example}

\begin{example}\label{ex:ten}
On $\Z_9\cup\{9\}$, develop the blocks $\{0,1,2,4,9\}$ and $\{2,3,5,7,8\}$ by the translations of $\Z_9$, fixing $9$. The $18$ blocks are distinct, because each starter meets $\Z_9$ in four or five points and so has trivial stabilizer. Each point of $\Z_9$ lies with $9$ in four blocks, and for the unordered cyclic distances $1,2,3,4$ the two starters contain $(2,2,1,1)$ and $(2,2,3,3)$ pairs, so this is a simple $2$-$(10,5,4)$ design. It has no signing.
\end{example}

By Chaudhry and Seberry~\cite{cs}, eight of the $21$ isomorphism types of $2$-$(10,5,4)$ designs have no signing; we have not identified which of them this is. Two computer searches confirm it. The first normalizes a spanning tree of $27$ of the $90$ flags; the $27$ tree equations and the $45$ parity equations have rank $71$, and the remaining conditions are evaluated on all $2^{19}$ solutions; none survives. The second makes the column of $9$ positive by block negations, the first common flag of each other point with $9$ positive by a point negation, and the least point of each block avoiding $9$ positive by a block negation; it lists for each point the sign vectors orthogonal to the column of $9$ (of sizes $3,12,48,96,\dots,96$), and, in point order, intersects every later list with the candidates orthogonal to the chosen vector, pruning when a list empties. No branch reaches depth six. As a control, the same program finds a signing of the $2$-$(10,5,4)$ design of Chaudhry, Greig and Seberry~\cite[Example~7.3]{cgs}.

\begin{example}\label{ex:conference}
The $22$ complements of single points of a $22$-set form a simple $2$-$(22,21,20)$ design. A signing would be a conference matrix of order $22$: zero diagonal, entries $\pm1$ elsewhere, and column Gram matrix $21I$. Since $22\equiv2\pmod4$ it could be made symmetric by negations, and Belevitch's condition~\cite[Lemma~10.4.1 and Theorem~10.4.2]{brouwer} would make $21$ a sum of two squares; modulo three both squares would vanish, forcing $9\mid21$. So the design is not signable.
\end{example}

%% file: signable-block-designs-v1.0.0/density.tex
\section{Signing at linear density}\label{sec:density}

We prove Theorem~\ref{density} by prescribing the number of negative products
at each pair. For an occurrence $B$ let $K_B$ be the convex hull in
$\mathbb R^P$ of the $0/1$ vectors $\delta_B(S)$, $S\subseteq B$, and put
\[
 K=\sum_{t=1}^b K_{B_t},\qquad c=(m_e/2)_{e\in P}.
\]
Thus $K$ consists of sums of one vector from each hull. Equivalently it is the
set of expected count vectors obtained by choosing a distribution on sign
patterns for each occurrence. Independent fair signs give $c\in K$.

\begin{proposition}[Prescribed counts]\label{density:counts}
Fix $k\ge3$. There exists $C_k$ such that for any family of blocks of size at
most $k$, repetitions allowed, and any $0<\rho\le1$ with
$\rho m_e\ge C_k d_e$ for every $e\in P$, every vector
\[
 t\in\Z^P\cap\bigl(\rho c+(1-\rho)K\bigr),\qquad t\bmod2\in L,
\]
is realized by an assignment of signs with exactly $t_e$ negative products
at every $e$. The multiplicities themselves need not be even.
\end{proposition}

We shall reserve some occurrences for corrections. In a group assigned to
$ij$ we will change the word of signs at $i$ while keeping its signed sums
against the other points, apart from $j$, fixed. The following consequence
of the forbidden-intersection theorem supplies the possible new distances
to the word at $j$. The weight of a word counts its minus signs.

\begin{lemma}\label{density:distance}
There are $\delta>0$ and $q_0$ such that, for $q\ge q_0$, if
$F\subseteq\{\pm1\}^q$ has at least $2^{(1-\delta)q}$ words, all of weight
parity $\pi$, then for all but at most $(q+1)2^{(1-\delta)q}$ words $z$
the Hamming distances from $z$ to $F$ include every integer $r$ satisfying
\[
 |r-q/2|\le q/16,\qquad r\equiv\operatorname{wt}(z)+\pi\pmod2.
\]
\end{lemma}

\begin{proof}
We use Frankl and R\"odl~\cite[Theorem~1.5(i), p.~262]{franklrodl},
as restated by Karamanlis and Dodos~\cite[(1.1)]{karamanlisdodos}, in the following integer form. Fix $0<\eta<p\le1/2$. For positive integers
$n,\ell$ with $\eta n\le\ell\le(p-\eta)n$, let $\mathcal A,\mathcal D$
be two families of subsets of an $n$-set with $|A\cap D|\ne\ell$ for
every $A\in\mathcal A,D\in\mathcal D$. Then
$\mu_p(\mathcal A)\mu_p(\mathcal D)\le(1-\gamma)^n$ for some
$\gamma=\gamma(\eta,p)>0$, where $\mu_p$ gives each set of size $a$
mass $p^a(1-p)^{n-a}$. We take $p=1/2$, $\eta=1/8$, so the bound on
the product of cardinalities is $4^n(1-\gamma)^n$.

For later use, the sum $S$ of $N$ independent fair signs satisfies
$\Pr(|S|\ge u)\le2\exp(-u^2/(2N))$ for $u>0$. Indeed
$\mathbb E\exp(sS)=(\cosh s)^N\le\exp(Ns^2/2)$ by the power series.
Apply Markov's inequality at $s=u/N$ to $S$ and $-S$.
Consequently at most $2^{q+1}\exp(-q/128)$ words have weight outside
$I=[q/2-q/16,q/2+q/16]$. Choose $\delta>0$ with
$\delta\log 2<1/128$ and $2^{-2\delta}>1-\gamma$.
The omitted words then number less than $2^{(1-\delta)q}/2$ for large $q$.

Fix an integer $r\in I$ and let $Z$ consist of the words of weight parity
$r-\pi$ missing distance $r$ to $F$. If $|Z|\ge2^{(1-\delta)q}$, both $F$
and $Z$ have a weight layer in $I$ of size at least
$2^{(1-\delta)q}/(2(q+1))$. Write $a,b$ for the two weights. The sets of
negative coordinates in these layers forbid cross intersection
$\ell=(a+b-r)/2$, since the distance is $a+b-2\ell$ at such an intersection.
Parity makes $\ell$ integral, and $5q/32\le\ell\le11q/32$.
The product of the layer sizes is at least
$4^q2^{-2\delta q}/(4(q+1)^2)$, greater than $4^q(1-\gamma)^q$ for large
$q$. This contradicts the cited theorem with $n=q$. Summing the exceptional
counts over at most $q+1$ distances proves the lemma.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{density:counts}]
If $P$ is empty there is nothing to prescribe. Otherwise put $h=\binom k2$.
We choose $C_k$ sufficiently large in terms of $k$ and the absolute constants
in Lemma~\ref{density:distance}. All occurrences are indexed separately.
Write $D_e$ for the union defining $d_e$.

\emph{Marking flags.}
At each point $i$ choose a basis of the span of the stars centred at $i$
from those stars, and mark one flag for each chosen vector. The marked stars
together span $L$. For $ij\in P$, all basis stars at $i$ from occurrences
through $ij$ are supported on the $d_{ij}-1$ pairs from $i$ to
$D_{ij}\setminus\{i\}$. They are independent, so there are at most
$d_{ij}-1$ of them. Counting also the other endpoint, at most $2(d_e-1)$
marked flags can affect the count at $e$.

\emph{Reserving occurrences.}
Put $g_e=m_e-2t_e$, the target sum of signed products. Give each occurrence
the option of being reserved, with probability $\rho$. For $\rho<1$,
conditional on leaving it unreserved, give it a sign pattern according to
distributions witnessing $(t-\rho c)/(1-\rho)\in K$. At $e$ the expected
reserved count is $\rho m_e$ and the expected unreserved product sum is
\[
 (1-\rho)m_e-2(t_e-\rho c_e)=g_e.
\]
If $\rho=1$ reserve everything. Then $t=c$ and $g=0$.

We can make one choice per occurrence so that the resulting reserve counts
$M_e$ and unreserved product sums $U_e$ satisfy
\[
 |M_e-\rho m_e|\le4h,\qquad |U_e-g_e|\le4h.
\]
To see this, use the option probabilities as variables in $[0,1]$, keeping
the sum for each occurrence equal to one. Fix variables that reach zero or
one. Initially impose the two expectation equations per pair. Drop any such
equation once it has at most $4h$ fractional variables with nonzero coefficient.
With $f>0$ fractional variables there are at most $f/2$ active occurrence
equations, since a single fractional term cannot sum with integers to one.
A reserve option contributes only to reserve counts, a pattern only to product
sums. Thus each variable occurs in at most $h$ pair equations, and fewer
than $f/4$ pair equations remain. There is a nonzero direction on the
fractional variables preserving all active equations. Move along it up to
the first boundary of the cube and repeat. At least one more variable is
fixed at each move. Each dropped equation was exact when dropped, and its
remaining terms can change by at most $4h$ in total since the coefficients
have absolute value at most one. This proves the two bounds.

\emph{Assigning and ordering groups.}
Assign to each $e$ exactly $\lfloor M_e/h\rfloor$ reserved occurrences
containing it, no occurrence twice. For any set $S$ of pairs, the union of
their lists has size at least $\sum_{e\in S}M_e/h$ by counting incidences.
This proves Hall's condition also for any subset of the requests, by taking
$S$ to be the pairs represented in it. Order the two endpoints of each pair
arbitrarily, writing $ij$ when $i$ is first.

Start with $S=P$. For $ij\in S$ call an assigned occurrence bad if its flag
at $i$ or $j$ is marked, or if its flag at some $x\ne i,j$ is marked and
$ix\in S$. Charge each bad occurrence to one such flag and to the pair
$ij$ in the endpoint case or $ix$ otherwise. Each charge uses a different
flag because assignments are disjoint. For each charged pair $e$ the flag
is at an endpoint in an occurrence through $e$. Thus there are at most
$2\sum_{e\in S}d_e$ bad occurrences. Some pair $e\in S$ has at most $2d_e$
bad occurrences of its own. Keep its other assigned occurrences as its
group $Q_e$, release the bad ones from this assignment, and remove $e$
from $S$. Repeat until $S$ is empty. Released occurrences remain reserved
and receive signs like the others.

Correct the pairs in reverse removal order. In $Q_{ij}$ both endpoint flags
are unmarked. If a flag at another point $x$ is marked, $ix$ was already
removed when $ij$ was removed, so $ix$ comes later in correction order.
Writing $q_e=|Q_e|$, we have
\[
 q_e\ge\lfloor M_e/h\rfloor-2d_e,\qquad M_e\ge C_k d_e-4h.
\]
In particular we can arrange simultaneously
\[
 q_e\ge M_e/(2h),\qquad q_e\ge q_0,\qquad q_e\ge256(d_e+h).
\]
Indeed $d_e\ge2$, so $M_e/d_e\ge C_k-2h$ and
$q_e/d_e\ge M_e/(hd_e)-1/d_e-2$. These lower bounds can be made
arbitrarily large uniformly in the family.

\emph{Initial signs.}
Give every reserved flag an independent fair sign. For $e=ij$, write
$q=q_e$ and let $y,z$ be the words of initial signs at $i,j$ in $Q_e$,
in the same order of occurrences. Condition temporarily on the initial
signs at the other points of this group. Partition all possible words $y'$
by weight parity and by the values
\[
 \sum_{B\in Q_e:\,x\in B} y'_B\sigma_{Bx}
 \qquad (x\in D_e\setminus\{i,j\}),
\]
where $\sigma_{Bx}$ denotes the initial sign in occurrence $B$.
If $x$ occurs $a_x$ times in the group its sum has at most $a_x+1$
values. Since $\sum_x a_x\le(k-2)q$, the arithmetic--geometric mean
inequality, with two extra factors one, bounds the number of classes by
\[
 2\prod_x(1+a_x)\le 2\bigl(1+(k-2)q/d_e\bigr)^{d_e}
 \le 2^{\delta q/2}.
\]
For the last inequality the base-two logarithm divided by $q$ is at most
$1/q+\log_2(1+(k-2)s)/s$ with $s=q/d_e$. Both terms are uniformly small
on increasing $C_k$.

Let $F$ be the class of $y$. Since $y$ is uniform, classes smaller than
$2^{(1-\delta)q}$ have combined probability at most $2^{-\delta q/2}$.
Given the partition and $y$, the word $z$ is still uniform. Thus except
with further probability at most $(q+1)2^{-\delta q}$, a sufficiently
large class $F$ realizes all distances to $z$ within $q/16$ of $q/2$
of the same parity as the initial distance $r_e$ from $y$ to $z$.
The bounds hold after removing the conditioning.

Let $R_e$ be the initial sum of signed products at $e$ over all $M_e$
reserved occurrences. We require also
\[
 |r_e-q/2|\le q/64,\qquad |R_e|\le q/32 .
\]
At a fixed pair the products on distinct reserved occurrences are independent
fair signs. Apply the tail estimate in the lemma to $q-2r_e$ and $R_e$.
The respective failure probabilities are at most
$2\exp(-q/2048)$ and $2\exp(-q^2/(2048M_e))$.
Let $A_e$ be the union of the four failures. Since $q\ge M_e/(2h)$,
the sum of the bounds is at most $\exp(-\alpha_k M_e)$ for some
$\alpha_k>0$ once $M_e$ is sufficiently large in terms of $k$.
Here one can first fix $\alpha_k$ smaller than each exponential rate,
then increase $C_k$ to absorb the constant and polynomial factors.

\emph{Simultaneous choice.}
Join two distinct pairs if they share a reserved occurrence. The event
$A_e$ uses only flags in reserved occurrences through $e$, so it is
independent of the collection of events at its nonneighbours. There are
at most $hM_e$ neighbours. Put $x_f=\exp(-\alpha_k M_f/2)$ for $f\in P$.
Enlarge $C_k$ so that $\max_f x_f\le1/2$ and
$2h\max_f x_f\le\alpha_k/2$. Since $\log(1-x)\ge-2x$ on $[0,1/2]$,
\[
 x_e\prod_{f\sim e}(1-x_f)
 \ge x_e\exp(-2hM_e\max_f x_f)
 \ge \exp(-\alpha_k M_e)\ge\Pr(A_e).
\]
The asymmetric Lov\'asz local lemma now gives a choice avoiding all failures.
For completeness put $B_S=\bigcap_{f\in S}\overline{A_f}$. We show
$\Pr(A_e\mid B_S)\le x_e$ for $e\notin S$ by induction on $|S|$.
The empty case follows from the display. At each step the chain rule
and the preceding bounds give $\Pr(B_S)\ge\prod_{f\in S}(1-x_f)>0$.
Split $S$ into the neighbours $J$ of $e$ and the nonneighbours $I$.
By independence and then the chain rule,
\[
 \Pr(A_e\mid B_S)
 \le \frac{\Pr(A_e\mid B_I)}{\Pr(B_J\mid B_I)}
 \le \frac{\Pr(A_e)}{\prod_{f\in J}(1-x_f)}
 \le x_e.
\]
Indeed, on exposing avoidance in $J$ one event at a time, each factor
in the denominator conditions on fewer than $|S|$ events. For $J$ empty
the denominator is one. One final application of the chain rule gives
$\Pr(B_P)>0$. Fix a successful choice.

\emph{Parity and exact corrections.}
Let $C_e$ denote the current negative count. Initially
$2(C_e-t_e)=g_e-U_e-R_e$, so
\[
 |C_e-t_e|\le 2h+q_e/64.
\]
The current vector modulo two is a sum of stars, one per negative flag.
Its difference from $t\bmod2$ is in $L$. Express that difference using
the marked stars and flip the selected flags once, including any selected
unreserved flags. Each error is now even and its magnitude has increased
by at most $2d_e$ at $e$.

In correction order, at $ij$ we will replace only the word at $i$ in
$Q_{ij}$ by a member $y'$ of its original class. No earlier replacement
uses these occurrences, and both endpoint words are still initial.
At $ij$ the change is even by the parity defining the class.
For $x\ne i,j$ the change at $ix$ would be zero with the initial signs
at $x$, by equality of the class sums and the relation between signed
sums and negative counts. In an occurrence where the sign at $x$ was
flipped in the parity step, a change of $b\in\{-1,0,1\}$ in its negative
indicator becomes $-b$. Thus the discrepancy is $-2b$, even and at most
two in magnitude. It affects only later pairs by our ordering. Pairs
avoiding $i$ do not change.

Consequently, just before treating $e$, its error $E=C_e-t_e$ is even and
\[
 |E|\le q_e/64+2h+2d_e+4d_e .
\]
Indeed each earlier discrepancy at $e$ is charged to a marked endpoint
flag through $e$ in a distinct group occurrence, so at most $2d_e$ such
flags can contribute. We need distance $r_e-E$ to the word at the second
endpoint. This has the initial parity and differs from $q_e/2$ by at most
\[
 q_e/32+2h+6d_e\le q_e/16
\]
by $q_e\ge256(d_e+h)$. Our choice of initial signs supplies this distance
in the original class. The replacement sets the count to $t_e$ without
changing any earlier count. Induction completes the assignment.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{density}]
For even counts $c$ is integral, and the parity test is $c\bmod2\in L$.
Take $\rho=1$ and $t=c$ in Proposition~\ref{density:counts}. This gives
balance at every pair. Necessity follows from Section~\ref{sec:parity}.
\end{proof}

\begin{corollary}\label{density:designs}
For fixed $k\ge3$, every $2$-$(v,k,\lambda)$ design with
$4\mid\lambda$ and $\lambda\ge C_k v$ is signable, repeated blocks allowed.
For $\lambda\equiv2\pmod4$ and $\lambda\ge C_k v$, a design is
signable if and only if the all-ones vector on $P$ belongs to $L$.
\end{corollary}

\begin{proof}
Each $d_e\le v$ and each $m_e=\lambda$. The target in the two cases is
respectively zero and the all-ones vector.
\end{proof}

In the second case Corollary~\ref{triangle} rules out a signing if three
points occur together in every block containing any two of them.
This extra hypothesis matters. Translate $\{0,1,2,4\}$ in $\Z_7$, with
a minus sign at the translate of $0$ and plus signs elsewhere in each block.
For each directed difference $1,2,4$ there are exactly two ordered pairs
in the starter, one starting at $0$ and one going from $x$ to $2x$
for $x$ equal to that difference. Reversal gives the other three differences.
Thus each point pair occurs twice with opposite products. Odd repetitions
of this signed $2$-$(7,4,2)$ design have arbitrarily large index
congruent to two modulo four.

\subsection*{Sharpness for simple families}

\begin{proposition}\label{density:sharp}
For each fixed $k\ge4$ there are infinitely many $v$ with a simple family
of $k$-subsets of a $v$-set in which every pair of points occurs, every pair
count is divisible by four and at least $(v-k)/8$, and which passes the
parity test but has no signing. Consequently every constant $C_k$ in
Theorem~\ref{density} is at least $1/8$.
\end{proposition}

\begin{proof}
Take a power of two $m\ge8$. We first construct four-sets. Use four
disjoint left sets $L_0,\ldots,L_3$ of size $m+1$ and a common right side
partitioned into $m$ disjoint sets $R_i=\{u_i,x_i,y_i,z_i\}$, $i\in\Z_m$.
Identify the four left sets with copies of one labelled set. We describe
the same construction in each copy $L$, suppressing the copy index.
Choose points $a,b$ and two disjoint triples outside them in $L$.
Include the $m$ ring blocks $B_i=\{a,b,u_i,u_{i+1}\}$.

\emph{The grids.}
For the first $m/2$ indices use the first triple as $c,d,e$ in that order,
and for the rest use the second. For grid $i$ abbreviate $u_i,x_i,y_i$
to $u,x,y$. Delete $ab,ad,ce$ from the complete graph on $L$ and double
$ac,bd,ae$. Both lists have vertex degrees $2,1,1,1,1$ at $a,b,c,d,e$,
so the multigraph is still $m$-regular.
Let $U,V,W$ be the three perfect matchings of $R_i$ containing respectively
$ux,uy,xy$. They are distinct since those edges meet pairwise.
Give the two copies of each doubled edge $U$ and $V$, give $cd$ the
matching $W$, and give every remaining single edge $U$.
For each left edge $pq$ take the two rectangles $\{p,q,r,s\}$ for $rs$
in its matching. These are distinct since different matchings are disjoint.
Every pair in $L\times R_i$ occurs $m$ times, once per incident left edge.

Remove the rectangles marked $+$ and insert those marked $-$ in the table.
\[
\begin{array}{c|ccc}
 & ux&uy&xy\\\hline
 ac&+&+&-\\
 bd&+&+&-\\
 cd&-&-&+
\end{array}
\]
Exactly the plus cells were present by the assignment of matchings.
Writing each pair as the sum of its point unit vectors, the net loss on
cross pairs is
$(ac+bd-cd)\otimes(ux+uy-xy)=(a+b)\otimes2u$.
Thus only $au,bu$ lose two each, restored by $B_{i-1},B_i$.
Every left--right pair now has count $m$. Only the ring contains $ab$.
Every other left pair occurs in at least one half of the grids, since
the two lists of deleted edges meet only at $ab$. Its count per grid is
constant on each half. It is at least two whenever present, as the
doubled edges $ac,bd$ drop from four to three and $cd$ rises from two
to three. Thus its total is at least $m$ and divisible by four since
$4\mid m/2$. All right pair counts so far are multiples of four since
the four copies make identical contributions.

\emph{Filling the other pairs.}
Label each left set by $\Z_{m+1}$. Include all transversals of the four
sets except the tuples
\[
 (s,t,s+t,s+2t),\qquad s,t\in\Z_{m+1}.
\]
Any two coordinates determine $s,t$ uniquely since the corresponding
determinant is a unit ($\pm1$ or $\pm2$ modulo the odd $m+1$).
Every pair between different left sets thus gains $(m+1)^2-1$ blocks.

Label the $4m$ right points by the elements of a binary vector space and
include every right four-set except those summing to zero. For fixed
distinct right points $r,s$, translation by $r+s$ pairs the other $4m-2$
points without fixed points. Its $2m-1$ pairs give exactly the omitted
four-sets through $rs$. Hence every right pair gains
\[
 \binom{4m-2}{2}-(2m-1)=(2m-1)(4m-4)
\]
occurrences. This and $(m+1)^2-1$ are at least $m$ and divisible by four.
Right blocks, transversals and the mixed blocks (rectangles and ring
blocks) differ in how many right points they contain or in how their left
points are spread over the four left sets. Rectangles use a single right group and ring blocks use
two consecutive groups, with a different right pair for each ring index.
Thus the entire family is simple.

\emph{Obstruction.}
Fix one left set and take $H_i$ to be all its cross pairs with $R_i$.
If the family were signable, each of these pairs would contribute
$(-1)^{m/2}=1$ in Lemma~\ref{product}. Each rectangle of this grid
induces a four-cycle, contributing one. The only other blocks inducing
any edges of $H_i$ are $B_{i-1}$ and $B_i$, each inducing the path
$a,u_i,b$. Thus their products at $ab$ multiply to one. Around the ring
all $m$ products at $ab$ agree, contradicting balance there.

\emph{Padding and ratios.}
At each old point three times its degree equals the sum of its pair
counts, so the degree is divisible by four, and it is at least $m$.
The total number of blocks is divisible by four as well. The grids and
rings occur in four copies, the transversals number
$(m+1)^4-(m+1)^2=(m+1)^2m(m+2)$, and the right blocks number
\[
 \frac{(4m)(4m-1)(4m-2)(4m-4)}{24},
\]
by summing their pair counts and dividing by six. This is a multiple of
four since the numerator is divisible by $32$ and the quotient is integral.

Append the same $k-4$ new points to every block. Each new pair count is
an old degree or the total block count, which is also at least $m$. Simplicity and the old obstruction
persist. We have $v=8m+k$, every pair occurs, the parity target is zero
and the minimum count is $m=(v-k)/8$.
Since $d_e\le v$ at every pair, each ratio $m_e/d_e$ is at least
$(v-k)/(8v)$. A constant $C_k<1/8$ would therefore apply to these families
for large $m$, which is impossible.
\end{proof}

%% file: signable-block-designs-v1.0.0/lineardesigns.tex
\section{Linear index in simple designs}\label{sec:lineardesigns}

\begin{theorem}\label{linear:designs}
For each $k\ge4$ there is a constant $\eta_k>0$ such that for every sufficiently large $v$ and every positive $m\le\eta_k v$ divisible by four for which $v$ is admissible for $(k,m)$, there is a simple $2$-$(v,k,m)$ design with no signing.
\end{theorem}

Thus even among simple designs passing the parity test the linear order in Theorem~\ref{density} is necessary. Indeed put $q=\operatorname{lcm}(4,k(k-1))$. Every positive multiple $m$ of $q$ gives integral replication and block count at every $v\ge k$. Taking the largest such multiple at most $\eta_k v$ gives $m\ge\eta_k v/2$ at every sufficiently large order. Alternatively, fix any integer $T\ge1/\eta_k$. Every sufficiently large $m\equiv0\pmod q$ gives an example at $v=Tm$, with index exactly $v/T$.

\subsection*{A ring on linearly many points}

\begin{lemma}\label{linear:ring}
For fixed $k\ge4$ there is a constant $A_k$ such that for every positive multiple $m$ of four there is a simple partial design of block size $k$ and index $m$ on at most $A_km$ points in which no sign assignment balances all saturated pairs.
\end{lemma}

\begin{proof}
Use the ring blocks $B_i=\{a,b,u_i,u_{i+1}\}\cup P_0$ for $i$ modulo $m$, where $P_0$ is a fixed set of $k-4$ new points. For each $i$ we give a graph $H_i$ on $a,b,u=u_i$ and a bounded number of private points. It contains $au,bu$ and omits $ab$. We cover its edges with triangles and induced four-cycles, aiming at multiplicity $m-2$ on $au,bu$ and $m$ elsewhere. Each triangle or cycle will receive its own block.

For $m\equiv8\pmod{12}$ a small table suffices. Use the complete graph on $a,b,u$ and three private points with just $ab$ deleted. Write $p\in\{a,b\}$ and $x,y,z$ for distinct private points. The entries count copies per unordered choice.
\[
\begin{array}{c|cccc}
\text{triangle}&pux&pxy&uxy&xyz\\ \hline
\text{copies}&(m-2)/3&(m+1)/3&(m+4)/6&(m-8)/6
\end{array}
\]
All entries are nonnegative integers. Calling them $d_1,\ldots,d_4$, the loads at $pu,px,ux,xy$ are respectively $3d_1=m-2$, $d_1+2d_2=m$, $2d_1+2d_3=m$ and $2d_2+d_3+d_4=m$.

Here is a table with bounded integer corrections that works for all sufficiently large multiples of four. Take eight vertices $R$ in four pairs, one pair $ab$ and three private pairs. Take a further five vertices $U$ consisting of $u$ and four private points. Let $H_i$ be the complete graph on these thirteen points minus the four pairs. Two private pairs together induce a four-cycle. Choose $t\in\{0,1,2\}$ so that
\[
3\mid m\abs{E(H_i)}-4-4t,
\]
and use $t$ distinct such cycles once each. Subtract their edges from the desired loads. The remaining weights have even degrees and total divisible by three.

For the triangles of $H_i$ start with the following multiplicities, rounded down.
\[
\begin{array}{c|cccc}
\text{triangle}&RRR&RRU&RUU&UUU\\ \hline
\text{copies before rounding}&m/9&m/9&m/12&m/9
\end{array}
\]
Before rounding, each edge receives $m$. For the three kinds of edge the coefficients of $m$ are $4/9+5/9$, $6/9+4/12$ and $8/12+3/9$. Thus the residual integer edge weights after rounding are bounded independently of $m$, have even degrees and sum to a multiple of three.

We express this residual as an integer sum of triangles. Clear each edge inside $R$ with a triangle using one vertex of $U$, subtracting as many copies as its weight, possibly negative. For each $r\in R$ the remaining vector of weights to $U$ has even sum. It is an integer combination of $\mathbf e_x+\mathbf e_y$ for distinct $x,y\in U$, since differences give every $\mathbf e_x-\mathbf e_z$ and hence we also obtain $2\mathbf e_x$. Use the corresponding triangles $rxy$. On the remaining complete graph on $U$ let the weights be $w_{xy}$, their sum $s$, and the degrees $d_x$. Use the triangle $U\setminus\{x,y\}$ with coefficient
\[
s/3-d_x/2-d_y/2+w_{xy}.
\]
These are integers, and summing over the three pairs disjoint from any given edge recovers its weight. There are only finitely many original residual vectors, so fixing one such expression for each gives bounded corrections. All final triangle multiplicities are therefore nonnegative for sufficiently large $m$.

\emph{Padding and capacity.}
Number the triangle occurrences within each $H_i$ by distinct slots $s$ starting at zero. There are at most $74m/3$ of them. Take $k-3$ disjoint new pools, each labelled modulo $N=25m$. To slot $s$ append the point labelled $s+ji$ in pool $j$ for $1\le j\le k-3$. Pad the four-cycles with $k-4$ fresh points per cycle. Every pool point occurs at most once for each $i$, so no pair involving it exceeds capacity $m$. The same bound holds for the other padding points. The only nonedges of $H_i$ used within cycle blocks are private pairs, each used at most twice. The ring supplies the missing two copies of $au_i,bu_i$ and all $m$ copies of $ab$. Each $u_iu_{i+1}$ occurs once. Different graphs share only $a,b$, and every triangle or cycle contains a private point. Thus all blocks are distinct, including when $k=4$, and the number of points is $O_k(m)$.

\emph{Saturation.}
In any completion at index $m$ no new block contains $ab$ or an edge of any $H_i$. Other pairs among the points used so far need not be saturated. If the saturated pairs balance, apply Lemma~\ref{product} to $E(H_i)$. Its right side is one since $m/2$ is even. Every triangle and cycle block contributes one. Blocks built for $H_j$ with $j\ne i$ meet the points of $H_i$ inside $\{a,b\}$, and the only other blocks meeting $H_i$ in an edge are $B_{i-1},B_i$. Each induces the path $a,u_i,b$ apart from isolated vertices. Hence the products at $ab$ in these two blocks are equal. Going round the ring makes all $m$ products equal, contradicting balance at $ab$.

For the finitely many remaining $m$ use Lemma~\ref{ring}, increasing $A_k$ to cover their point counts.
\end{proof}

\subsection*{Decomposition with forbidden blocks}

We record the precise inputs from Glock, K\"uhn, Lo and Osthus~\cite{gklo}, using the page numbers of version 3. Here $r$ denotes uniformity. A complex $G$ is a downward closed family, $G^{(i)}$ its $i$-sets, and $G(b)$ the link consisting of sets disjoint from $b$ whose union with $b$ is a face, on the ground set with $b$ removed. Intersections use the intersection of the ground sets. For an $f$-graph $Y$, $G[Y]$ retains the faces all of whose $f$-subsets belong to $Y$, and $G-Y$ retains those containing no member of $Y$. The clique complex $H^{\leftrightarrow}$ of an $r$-graph $H$ consists of the sets all of whose $r$-subsets are edges \cite[Definition~2.1 and following notation, pp.~7--8]{gklo}.

For $0\le r<f$, $0\le\epsilon,\xi\le1$, a full $(\epsilon,\xi,f,r)$-complex on $n$ vertices has the following properties \cite[Definition~4.1, p.~9]{gklo}.
\begin{itemize}
\item For some common $d\in[\xi,1]$, every $r$-face lies in $(d\pm\epsilon)n^{f-r}$ $f$-faces and at least $\xi n^f$ $(f+r)$-faces.
\item Either there are no $r$-faces or there is a set of at least $\xi n$ vertices such that each $r$-set $e$ in it admits at least $\xi n^{f-r}$ $(f-r)$-sets $Q$ disjoint from $e$ with every $r$-subset of $e\cup Q$ other than $e$ an $r$-face.
\end{itemize}
An $(\epsilon,\xi,f,r)$-complex requires $G[Y]$ to be full for some $f$-graph $Y$ on the same vertices. For an $(\epsilon,\xi,f,r)$-supercomplex, for every $0\le i\le r$ and every collection of between one and $2^i$ distinct $i$-faces, the intersection of their links must be an $(\epsilon,\xi,f-i,r-i)$-complex \cite[Definition~4.3, p.~10]{gklo}.

An $r$-graph $F$ is weakly regular if for each $0\le i<r$ the degrees of $i$-sets are zero or a common $s_i$ \cite[Definition~1.3, p.~3]{gklo}. For $F$-divisibility of $G$, every $i$-set degree in $G^{(r)}$ must be divisible by the gcd of the $i$-set degrees in $F$, for each $0\le i<r$. An $F$-decomposition partitions $G^{(r)}$ into copies of $F$ whose vertex sets are $f$-faces of $G$, where $f=|V(F)|$. It is $\kappa$-well separated if two distinct copies meet in at most $r$ vertices and each $r$-set belongs to at most $\kappa$ of the vertex sets \cite[pp.~2, 7 and Definitions~4.5--4.6, p.~10]{gklo}.

The hierarchies below take constants sufficiently small from right to left \cite[p.~6]{gklo}.
\begin{enumerate}
\item An $r$-graph on $n$ vertices is $(c,H,p)$-typical if each collection of $j\le H$ distinct $(r-1)$-sets has common neighbourhood of size $(1\pm c)p^j n$ \cite[p.~3]{gklo}. For $1/n\ll c,p,1/f$ and $1\le r<f$, such a graph with $H=2^r\binom{f+r}r$ has clique complex an $(\epsilon,\xi,f,r)$-supercomplex with
\[
\epsilon=2^{f-r+1}c/(f-r)!,\qquad
\xi=(1-2^{f+1}c)p^H/f!
\]
by \cite[Example~4.10, p.~12]{gklo}.
\item For $1/n\ll\epsilon,\xi,1/f$ and $1\le r<f$, if $G$ is an $(\epsilon,\xi,f,r)$-supercomplex on $n$ vertices and $Y$ an $f$-graph on those vertices with maximum $r$-set degree at most $\epsilon n^{f-r}$, then $G-Y$ is a
$(2^{r+2}\epsilon,\xi-2^{2r+1}\epsilon,f,r)$-supercomplex \cite[Proposition~4.13, p.~13]{gklo}.
\item For each positive integer $r$, if $1/n\ll1/\kappa,\epsilon\ll\xi,1/f$, $f>r$, $F$ is a weakly regular $r$-graph on $f$ vertices and $G$ an $F$-divisible $(\epsilon,\xi,f,r)$-supercomplex on $n$ vertices, then $G$ has a $\kappa$-well separated $F$-decomposition \cite[Theorem~4.7, p.~10]{gklo}.
\end{enumerate}

\begin{lemma}\label{linear:avoid}
For each $k\ge4$ there is $\delta>0$ such that for all sufficiently large $v$ the following holds. Let a simple graph on $v$ vertices have complement of maximum degree at most $\delta v$, degrees divisible by $\ell=k-1$, and edge count divisible by $h=\binom k2$. Given any forbidden $k$-sets with each pair in at most $v$ of them, the graph has a $K_k$-decomposition avoiding all of them.
\end{lemma}

\begin{proof}
Take $r=2$, $f=k$, $p=1$, $\xi_0=1/(4k!)$. Choose $\kappa$ large and $c>0$ small enough that the parameters in the first input satisfy $\xi-32\epsilon\ge\xi_0$ and $1/\kappa,16\epsilon\ll\xi_0,1/k$ for the third. Fix $\delta=c/(2H)$. For sufficiently large $v$, at most $H(1+\delta v)\le cv$ vertices are lost from a common neighbourhood of at most $H$ vertices, counting the vertices themselves. Thus typicality holds. The forbidden sets have maximum pair degree at most $v\le\epsilon v^{k-2}$ for sufficiently large $v$. The first two inputs with $n=v$ therefore give, after deletion, a $(16\epsilon,\xi_0,k,2)$-supercomplex, weakening the lower bound if necessary. All constants were fixed before taking $v$ large. Deleting $k$-sets leaves the graph layer unchanged. The graph $K_k$ is weakly $(h,\ell)$-regular and the stated divisibilities give exactly $K_k$-divisibility. The third input now gives the required decomposition on allowed faces.
\end{proof}

\subsection*{Completing the partial design}

\begin{lemma}\label{linear:complete}
Fix $k\ge4$ and $A>0$. For some $\eta>0$ and all sufficiently large $v$, if $1\le m\le\eta v$ and $v$ is admissible for $(k,m)$, every simple partial design of block size $k$ and index $m$ on at most $Am$ points embeds in a simple $2$-$(v,k,m)$ design.
\end{lemma}

\begin{proof}
Keep $\ell,h,\delta$ from Lemma~\ref{linear:avoid}. Take $B>6\ell(k-2)$ integral and put $D=A+\ell(3\ell+B)+3\ell$. Choose $\eta\le1$ so small that
\[
D\eta\le\delta,\qquad kD\eta<1/2,\qquad 6\ell D\eta<\ell/4.
\]
Place the partial design on $W$ in a set of $v$ vertices. From $mK_v$ subtract the cliques of its blocks. The remainder has nonnegative multiplicities, degrees divisible by $\ell$ and edge count divisible by $h$, by admissibility. For each pair independently place its remaining copies in as many distinct layers as there are copies. This gives simple graphs $G_1,\ldots,G_m$, each containing every pair outside $\binom W2$.

Write $\rho(G)$ for the vector of degrees modulo $\ell$ together with edge count modulo $h$, and put $P_j=\sum_{i\le j}\rho(G_i)$, so $P_0=P_m=0$. For each $1\le j<m$ we shall construct a simple graph $D_j$ with $\rho(D_j)=P_j$ and extend each edge of $D_j$ to a $K_k$. All these cliques over all $j$ will be edge-disjoint and avoid $\binom W2$.

For each such clique keep its vertex set as a block, deleting its base edge from $G_j$ and all its other edges from $G_{j+1}$. The required copies are present. A whole clique has zero residue, so the deletions at boundary $j$ have residues $P_j$ and $-P_j$ in the respective layers. The adjusted layer $i$ therefore has residue $\rho(G_i)-P_i+P_{i-1}=0$.

\emph{Choosing the base edges.}
Process the boundaries in order. At boundary $j$ prescribe at each vertex the degree in $[\ell,2\ell-1]$ with the required residue. The sum agrees modulo $\ell$ with twice the prefix edge count. Add $\ell$ to the degrees of some $s$ distinct vertices, $0\le s<k$, to obtain agreement modulo $k\ell=2h$. This makes the sum even and gives the required edge count modulo $h$. All degrees lie in $[\ell,3\ell]$.

Forbid $\binom W2$ and all edges of earlier cliques. The forbidden degree is at most $Dm$ by the bound below. List the prescribed stubs consecutively by vertex around a circle and pair opposite stubs. No loop occurs since each group occupies at most half the circle for large $v$. For a forbidden edge or an extra copy of an edge $uv$, choose another edge $xy$ outside $\{u,v\}$ and all neighbours of $u,v$ in the current multigraph or forbidden graph. At most $2(1+3\ell+Dm)3\ell<\ell v/2$ edges meet these excluded vertices, and there are at least $\ell v/2$ edges. Replace $uv,xy$ by $ux,vy$. The new edges are allowed and previously absent. The number of forbidden copies plus the sum of the excesses over one at occupied pairs strictly decreases. This gives the required $D_j$.

\emph{Extending the edges.}
Reserve all edges of $D_j$ before extending any. Starting from each base edge in turn, add one vertex at a time, avoiding all forbidden, reserved and already used edges from it to the current vertices. Also avoid vertices already used $Bm$ times as extra vertices over all boundaries. The total number of extra uses is at most $3\ell v m(k-2)/2$, so fewer than $v/4$ vertices are at capacity. A vertex serves as a base endpoint at most $3\ell m$ times. Thus, including all completed cliques, the pairs of $W$ and the current reservations, the degree to avoid is at most
\[
Am+\ell(3\ell+B)m+3\ell\le Dm.
\]
This bound holds inductively, since only completed cliques need be recorded and a new clique uses no vertex twice. Fewer than $k$ current vertices exclude at most $k(1+Dm)$ further choices, leaving a vertex available. This proves the construction and the degree bound used above.

\emph{Finishing the layers.}
Each adjusted layer has complement of maximum degree at most $Dm\le\delta v$. Apply Lemma~\ref{linear:avoid} successively, forbidding all original blocks, all auxiliary cliques and all blocks already taken from earlier layers. At every stage the blocks taken and the unprocessed edges together account for exactly $m$ copies of each pair. Thus the forbidden $k$-sets have maximum pair degree at most $m\le v$. The same threshold on $v$ works for every layer. Within a layer the cliques are edge-disjoint, and between layers the exclusions ensure simplicity. All initially saturated pairs were absent from every layer and receive no further blocks.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{linear:designs}]
Apply Lemma~\ref{linear:complete} with $A=A_k$ to Lemma~\ref{linear:ring}. A signing of the completed design would balance every saturated pair of the partial design.
\end{proof}

%% file: signable-block-designs-v1.0.0/simplepairs.tex
\subsection*{Simple pairs}\label{sec:simple}

\begin{proposition}\label{simple:large}
For every $k\ge21$ there are simple designs as in Theorem~\ref{intersections}, of index $2\bmod4$, with opposite outcomes of the parity test.
\end{proposition}

\begin{proof}
We use the four-point switch again. The main issue is to arrange distinct blocks both for correcting pair multiplicities and for correcting signs. We first specify disjoint groups of possible blocks. In each group we prescribe several alternatives, with probabilities giving the right counts in expectation. Elementary linear algebra lets us make all but a bounded number of choices integral while keeping the counts. We allow for the remaining errors when sizing the groups.

\paragraph{The types.}
Write
\[
v=\begin{cases}
5k/2+1&8\mid k,\\
3k-4&k\equiv3\pmod4,\\
3k-2&\text{otherwise},
\end{cases}
\qquad
n=v-6,\quad R=\frac{v-1}{k-1},\quad F=\frac{3-R}{2},\quad M=\frac{vR}k .
\]
Take the strip $\{0,1,2,3\}$, two more points $x,y$, and a pool $W$ of $n$ points. We construct $X$ directly. In $Y$ each strip pair is replaced by its complement, preserving both Gram matrices as before. The following table gives the part $T$ outside $W$ of each block of $X$ and the mass per choice, with $1\le i<j\le3$ for pairs, $1\le i\le3$ for single indices and $u\in\{x,y\}$.
\[
\begin{array}{c|ccccccc}
T&0123&0i&ij&0iu&ijxy&u&\varnothing\\ \hline
\mu_T&F&1/3-F&2/3-F&1/3&1/3&R-2&M+11/2-9R/2
\end{array}
\]
Omit a zero mass. Indeed $5k/2+1\le v\le3k-2$, so $0\le F<1/4$. The last mass increases with $v$ on this interval, from $1/2-5/(2(k-1))$ to $1-6/k$. Every mass is at most one, and except for the full strip each is at least $1/12$.

The strip pairs have mass one each, and each strip point has mass $F+3(1-F)=R$. Each $0u$ receives three thirds, each $iu$ one third from $0iu$ and two from $ijxy$ with the other strip index varying, and $xy$ three thirds. Each $u$ has mass $2+R-2=R$, and summing the table gives $M$. Spread each mass uniformly over the $N_T=\binom n{s_T}$ fillings, $s_T=k-|T|$. This gives replication $R$ at every pool point by the total, and the sums of pair counts at a special point and then at a pool point give one on every remaining pair by symmetry. In $Y$ the only types containing any two of $0,x,y$ contain all three. Thus Corollary~\ref{triangle} obstructs $Y$ at any index $2\bmod4$.

\paragraph{Scale.}
We have $n\ge55$, $17\le k-4$ and $k\le n/2$. Put $S=\binom n{k-4}$. Then
\[
N_T\ge S\ge\binom n{17}>7\cdot10^6 n^4 ,
\]
by evaluation at $55$ and monotonicity of the ratio to $n^4$. Choose $\lambda\equiv2\pmod4$ in $[0.8S,0.9S]$ clearing the denominators of the masses, $R$ and $M$. Indeed twice the odd part of $3k(k-1)$ and all its odd multiples suffice. For $v=3k-2$ we have $R=3$, $M=9-6/k$ and $8\nmid k$. For $v=3k-4$ we have $F=1/(k-1)$ and $k-1\equiv2\pmod4$. In the remaining case $R=5k/(2(k-1))$, $F=(k-6)/(4(k-1))$ and $M=5v/(2(k-1))$. The interval exceeds the spacing of these multiples.

The desired probability of each block is $p_T=\lambda\mu_T/N_T$. It is at most $0.9$, and at most $1/2$ in every type where we use mutually exclusive alternatives below. In fact these latter types have $s_T\ge k-2$, and
\[
\binom n{k-2}/S
=\frac{(n-k+4)(n-k+3)}{(k-3)(k-2)}> 9/5
\]
using $n\ge5k/2-5$.

\paragraph{Groups of possible blocks.}
Fix distinct anchors $\alpha,\beta\in W$. A request below specifies a type and a pattern. For a request of size $L$ make $\lceil L/p_T\rceil$ groups with that pattern, all disjoint in blocks, also across requests. The alternatives specified for a group each have probability $p_T$, with the remaining probability assigned to the empty selection. The count of groups taking each specified alternative thus has expectation at least $L$. In describing fillings only the varying points are shown. Within a group the remainder is common, disjoint from all displayed alternatives.
\begin{enumerate}
\item For each pair of points make a request of size $100n^2$ for use in signing. Choose a positive type other than the full strip containing the required special points, using the singleton $u$ for a pair from $u\in\{x,y\}$ to the pool. Such choices exist by the table. Put any required pool points in the common remainder. Use four further distinct pool points $a,b,c,d$, with fillings differing by $ac,ad,bc,bd$. The single nonempty alternative selects all four.
\item For testing parity use requests of size $100n^2$ with two fillings differing by a single exchange, both selected together. In type $x$, for each $w\in W$ fix one reference point in $W\setminus\{w\}$ and compare it with every other point there, keeping $w$ in the remainder. In each plain type $0i$ compare $\alpha$ with each other pool point.
\item For each of the six plain strip pairs, the types $x,y$ and the empty type, and each $w\ne\alpha$ in $W$, request size $200n^2$ for exchanges $w,\alpha$. The two alternatives each select one of the two blocks.
\item For every ordered pair $u,w$ of distinct nonanchors in $W$ use the plain type $12$ and request size $5000n^2$. The two alternatives select respectively the two blocks with additions $uw,\alpha\beta$ or the two with additions $u\alpha,w\beta$.
\end{enumerate}

Here are bounds for the greedy choice. The first three items together have at most $3n^2$ requests. In each participating type $p_T N_T\ge\lambda/12$, and $\lambda>5\cdot10^6 n^4$. Thus the fraction of fillings used by those items in any type is at most
\[
4\cdot3n^2(200n^2+1)\,12/\lambda<0.006 .
\]
The groups of the last item are made after those of the first three. For the last item $\mu_{12}\ge5/12$, so the additional fraction is at most
$4n^2(5000n^2+1)\,12/(5\lambda)<0.010$.
In the first item a uniformly random choice of the remainder and four points makes each filling uniform conditional on containing the required pool points. In the second and third each filling is uniform conditional on including one named point and excluding one, with possibly one further inclusion. Each conditioning event has probability greater than $1/25$ under uniform filling, since $s_T\ge k-4\ge 3n/10$ in these items and $s_T\le n/2$. For the last item the probability of the two inclusions and two exclusions is
\[
\frac{s_T(s_T-1)(n-s_T)(n-s_T-1)}{n(n-1)(n-2)(n-3)}>1/30
\]
since $1/3\le s_T/n\le1/2$ and $n\ge55$. For the first three items a union bound gives failure probability at most $4\cdot25\cdot0.006<1$. In type $12$ the first three items use at most $0.006/5$ and the last at most $0.010$. For the last item the four conditional classes are disjoint and their denominators equal, so the union bound there is at most $30(0.010+0.006/5)<1$.
Give every ungrouped block a separate binary choice with probability $p_T$ of selection.

\paragraph{Rounding the support.}
Impose as linear equalities the expected counts of each type, the pool replications, the mixed and pool pair counts, and the total for each specified alternative of each request. There are at most
\[
20+7n+\binom n2+\binom{n+6}2+n(n-2)+3(n-1)+18(n-1)+2(n-2)(n-3)
\le 5n^2
\]
equalities apart from the condition that probabilities within each group sum to one. The initial probabilities are feasible. While more groups than this have two or more positive probabilities, choose a direction transferring mass between two options in each such group. A nonzero linear combination preserves all equalities by dimension. Move along it until a positive probability becomes zero. Iteration leaves at most $5n^2$ undecided groups.

Round those groups to empty. Each request count has fallen by at most $5n^2$. Restore the integral type totals $\lambda\mu_T$ by adding previously unselected ungrouped blocks of the appropriate types. There are enough since at least $(1-0.016-0.9)N_T$ such blocks were unselected after rounding, and at most $20n^2$ blocks in total need adding. All mixed and pool pair counts and pool replications now differ from target by at most $E=20n^2$, since the losses and additions are each at most $E$.

\paragraph{Mixed pairs and replication.}
For each $w\ne\alpha$ correct its six mixed counts and its replication by exchanging $w$ with $\alpha$ in groups of the third item. Take errors to mean target minus actual. The four strip errors $e_0,\ldots,e_3$ have even sum since all strip sizes are even and the targets agree. Use coefficients $e_i$ on $0i$ for $1\le i\le3$, then add $(e_0-e_1-e_2-e_3)/2$ times the combination $01+02-12$ of plain types. This corrects the four errors, with sum of absolute coefficients at most $9E$ and each at most $3E$. The singleton types correct the two other mixed counts with coefficients of magnitude at most $E$. Use the empty type for the remaining replication error, of magnitude at most $5E$ since the signed sum of the strip coefficients is $(e_0+e_1+e_2+e_3)/2$.

One exchange changes the count at $w$ in that type by one in the chosen direction. Each direction has at least $195n^2$ groups, more than $5E$. Only the mixed counts and replications of $w,\alpha$ can change in this step. Totals over $W$ are correct by the type counts, so $\alpha$ is correct once every other pool point has been treated.

\paragraph{Pool pairs.}
Let $z$ be the remaining error on pool pairs. It has zero weighted degrees since replications and mixed counts are exact. Each $w\ne\alpha$ was exchanged at most $(9+2+5)E=16E$ times. An exchange alters only pairs incident with the two exchanged vertices. Thus $|z_{uw}|\le33E$ off $\alpha$, and $|z_{u\alpha}|\le33nE$ by zero degree. For ordered distinct nonanchors use
\[
C_{uw}=\mathbf e_{uw}+\mathbf e_{\alpha\beta}-\mathbf e_{u\alpha}-\mathbf e_{w\beta}.
\]
For each unordered nonanchor pair in one orientation subtract $z_{uw} C_{uw}$. The remaining spokes at $u$ have opposite values $d_u,-d_u$ at $\alpha,\beta$, with $|d_u|\le66nE$. The two anchor equations give zero at $\alpha\beta$ and $\sum d_u=0$.

To distribute the corrections, let $N=n-2$ and take the antisymmetric real array $(d_u-d_w)/N$, of row sums $d_u$. Round it to an antisymmetric integer array $a$ of the same row sums within the floors and ceilings of the entries. Indeed the graph of fractional entries has no vertex of degree one, so if nonempty it contains a cycle. Add a common amount along the cycle and subtract it in reverse until another entry becomes integral. We obtain $|a_{uw}|\le132nE/(n-2)+1\le138E$. For each unordered pair in one orientation, $a_{uw}(C_{wu}-C_{uw})$ contributes $a_{uw}$ at $u\alpha$ and $-a_{uw}$ at $w\alpha$, and the reverse at $\beta$. This expresses the whole error with coefficient of magnitude at most $(33+138)E=3420n^2$ on each ordered cycle. Switching a group in the fourth item between its alternatives realizes one unit in either direction, with all contributions involving the common remainder cancelling. There are at least $4995n^2$ groups in each direction. We have a simple design $X$, leaving the first two items untouched.

\paragraph{Parity.}
Let $H$ induce even degrees in all blocks of $X$, with edge bits in $\F_2$. In the second item the comparisons at $w$ in type $x$ make all pool edges at $w$ equal, hence all pool edges have a common bit $h$. A pool block gives $(k-1)h=0$, which we use in the next three reductions, and the singleton types in the first item give bit $(k-2)h=h$ from $x,y$ to every pool point.

The comparisons in plain $0i$ make the bits from each strip point to the pool constant. At a pool point of such a block the two constants sum to $(k-3)h=0$, so all are equal to some $d$. Plain strip pairs give bit $(k-2)d$ on each strip edge. In type $0iu$ the equations at $0,i$ now give bit $d$ from both to $u$. At $x$ in $ijxy$ we get bit $(k-4)h=h$ on $xy$. All types used have positive integral counts. Thus the strip and its edges to the outside contribute an even number of edges in $H$. Outside the strip either $h=0$ or $k$ is odd, in which case $v\equiv1\pmod4$ and $\binom{v-4}2$ is even. This proves the parity test for $X$.

\paragraph{Exact signs.}
In each selected group of the first item, for its designated pair $i,j$ put pluses at $i$ and three pluses and one minus at $j$. At every other point balance its signs over the group, possible since it occurs twice or four times if present. Flipping $i$ throughout changes the number of negative products at $ij$ by two and changes no other count. Apply independent fair point negations to the template, common to all occurrences of the point in this group. This makes the direction of the change fair and each product individually fair. Give each block outside these groups independent fair signs.

Apply the same linear rounding argument to these choices, a whole template with point negations being one option for a group. Preserve the expected counts of negative products on all pairs and the expected number of groups available in the increasing direction for each pair. There are $2\binom v2<2n^2$ equations. Choose any remaining options in the undecided groups. All errors in negative counts are then at most $8n^2$ and each pair has at least $95n^2/2-2n^2$ groups in each direction.

The parity error belongs to the span of the block stars since both the target and the current parities do. Correct it by flipping at most $\binom v2<n^2$ flags, using a basis of stars. Discard from the reserve every group touched by these flips. Every error is now even, of magnitude at most $9n^2$, and the remaining groups in either direction suffice to correct it in steps of two without affecting any other pair. This signs $X$ and finishes the proof.
\end{proof}

\begin{proposition}\label{simple:finite}
For each $6\le k\le20$ there are simple pairs as in Theorem~\ref{intersections} with opposite outcomes of the parity test.
\end{proposition}

\begin{proof}[Proof by finite certificates]
The data and the complete check are in \texttt{code/simple\_pairs\_6\_20.py} of the release repository. Here are the parameters. Each row specifies $n$ moving points, $v-n$ fixed points, a group of order $g$ and $b_0$ base blocks. The index is $gL$.
\begin{center}\small
\begin{tabular}{rrrrrr}
\toprule
$k$&$v$&$n$&$g$&$L$&$b_0$\\
\midrule
6&16&9&9&6&48\\
7&21&13&13&54&540\\
8&21&15&15&42&315\\
9&25&19&171&54&450\\
10&25&19&171&54&360\\
11&29&23&253&330&2436\\
12&29&23&253&66&406\\
13&37&31&465&78&666\\
14&37&31&465&546&3996\\
15&37&31&465&210&1332\\
16&41&35&105&150&1025\\
17&49&43&903&102&882\\
18&49&43&903&102&784\\
19&53&47&1081&342&2756\\
20&53&47&1081&570&4134\\
\bottomrule
\end{tabular}
\end{center}

On $\Z_n$ act by $z\mapsto az+b$ for every $b$ and for $a$ in a multiplicative group of units. Use $\{1\}$ for $k=6,7,8$, $\{1,11,16\}$ for $k=16$, and the nonzero squares modulo the prime $n$ otherwise. Each row of \texttt{DATA} specifies the signs on the fixed points numbered from zero, a signed sum $q$ on the moving points and a count of base blocks. A dot means absence. If $s$ moving points are needed, assign pluses to the first $(s+q)/2$ and minuses to the rest. Develop each signed block by the whole group, moving the signs with the points.

For $k=6,7,8,16$ the ordered fillings are in \texttt{POOLS}, one string per base block, with digits $0,\ldots,9,\mathrm{a},\ldots,\mathrm{z}$ representing $0,\ldots,35$. Otherwise, for each fixed support use successive lexicographically first $s$-subsets with full orbit and orbit different from all those already used for that support. Order each subset increasingly. The checker distinguishes orbits by the least binary mask of an image containing zero, trying every multiplier and translating each point to zero in turn. The number of times this minimum occurs is the order of the stabilizer. Thus the verification of full and distinct orbits gives simplicity.

For each orbit of unordered pairs of size $h$, the checker counts $Lh$ incidences and signed product sum zero among the base blocks. It suffices to check these totals since development multiplies both by $g$ and distributes them equally. Fixed pairs are singletons and a mixed orbit has size $n$. Moving pairs are classified by differences up to sign and multiplication by the allowed units. A class of $d$ nonzero differences gives $nd/2$ pairs. With just one moving pair orbit a filling contributes $\binom s2$ and $(q^2-s)/2$ to its two totals. This verifies the design and the signing of $X$.

Finally the checker tests the switch on each fixed support. At $k=7$ use the reflection exchanging the triples $\{0,1,2\}$ and $\{3,4,5\}$ as above. At every other size complement pairs on $\{0,1,2,3\}$ as in Proposition~\ref{simple:large}. The fixed supports are of the required forms, and after switching they meet $\{0,6,7\}$ for $k=7$, or $\{0,4,5\}$ otherwise, in zero, one or three points. These checks persist on development. The orthogonal map is invertible, fixes $\one$ and preserves the two Gram matrices, so $Y$ is simple with the same parameters and intersections. Since $gL\equiv2\pmod4$, Corollary~\ref{triangle} gives the obstruction.
\end{proof}

\paragraph{A simple pair at block size five.}

%% file: signable-block-designs-v1.0.0/formal.tex
Lemma~\ref{product} and its parity consequence (stated for a signing of the whole family), Corollary~\ref{triangle}, and the bound $\lambda\ge k-1$ of Lemma~\ref{sunflower}, for a signable family whose core pairs all have the same nonempty set of occurrences, are formalized in Lean~4 with the library Mathlib, for finite families of block occurrences with arbitrary multiplicities. So is the necessity half of Theorem~\ref{triples}, in the form used in its proof, for points carrying a linear order: in a signable family, a set of triples that contains every block sharing a pair of points with one of its members has a number of elements divisible by four. The final step of Lemma~\ref{ring} is formalized in an abstract form: it assumes that the listed ring blocks are exactly those through $a$ and $b$, together with the degree conditions and the even sums of half-multiplicities for the pairs of the grids, and it excludes a signing of the whole family. The construction of the grids, and the check that it meets these hypotheses, are not formalized. The example after Corollary~\ref{density:designs} is formalized too: every pair of residues modulo seven lies in exactly two translates of $\{0,1,2,4\}$, and the stated signs are a signing; both are checked by evaluation. The proofs were compiled with the pinned versions of Lean and Mathlib on the author's computer and by a continuous-integration run. The other results, including Proposition~\ref{completion}, Theorems~\ref{density} and~\ref{linear:designs}, Propositions~\ref{simple:large} and~\ref{simple:finite}, and the computer searches, are not formalized. The README of the release repository lists the formal statements.

%% file: signable-block-designs-v1.0.0/main.bbl
\begin{thebibliography}{99}
\bibitem{alwz} R. Alweiss, S. Lovett, K. Wu and J. Zhang. Improved bounds for the sunflower lemma. \textit{Annals of Mathematics} \textbf{194} (2021), 795--815. \href{https://doi.org/10.4007/annals.2021.194.3.5}{doi:10.4007/annals.2021.194.3.5}.
\bibitem{brouwer} A. E. Brouwer and W. H. Haemers. \textit{Spectra of Graphs}. Springer, 2012. Author copy at \url{https://homepages.cwi.nl/~aeb/math/ipm/ipm.pdf}.
\bibitem{cgs} G. R. Chaudhry, M. Greig and J. Seberry. On the $(v,5,\lambda)$-family of Bhaskar Rao designs. \textit{Journal of Statistical Planning and Inference} \textbf{106} (2002), 303--327. \href{https://doi.org/10.1016/S0378-3758(02)00220-3}{doi:10.1016/S0378-3758(02)00220-3}.
\bibitem{cs} G. R. Chaudhry and J. Seberry. On the $(10,5,\lambda)$-family of Bhaskar Rao designs. \textit{Bulletin of the Institute of Combinatorics and its Applications} \textbf{23} (1998), 83--87.
\bibitem{chlr} C. J. Colbourn, R. C. Hamm, C. C. Lindner and C. A. Rodger. Embedding partial graph designs, block designs, and triple systems with $\lambda>1$. \textit{Canadian Mathematical Bulletin} \textbf{29} (1986), 385--391. \href{https://doi.org/10.4153/CMB-1986-061-4}{doi:10.4153/CMB-1986-061-4}.
\bibitem{dezafrankl} M. Deza and P. Frankl. Every large set of equidistant $(0,+1,-1)$-vectors forms a sunflower. \textit{Combinatorica} \textbf{1} (1981), 225--231. \href{https://doi.org/10.1007/BF02579328}{doi:10.1007/BF02579328}.
\bibitem{dl} W. de Launey. Signing balanced incomplete block designs over the group of order two. \textit{Journal of Combinatorial Mathematics and Combinatorial Computing} \textbf{11} (1992), 73--82.
\bibitem{dls} W. de Launey and D. G. Sarvate. Non-existence of certain GBRDs. \textit{Ars Combinatoria} \textbf{18} (1984), 5--20.
\bibitem{erdosrado} P. Erd\H{o}s and R. Rado. Intersection theorems for systems of sets. \textit{Journal of the London Mathematical Society} \textbf{35} (1960), 85--90. \href{https://doi.org/10.1112/jlms/s1-35.1.85}{doi:10.1112/jlms/s1-35.1.85}.
\bibitem{franklrodl} P. Frankl and V. R\"odl. Forbidden intersections. \textit{Transactions of the American Mathematical Society} \textbf{300} (1987), 259--286. \href{https://doi.org/10.1090/S0002-9947-1987-0871675-6}{doi:10.1090/S0002-9947-1987-0871675-6}.
\bibitem{gibbonsmathon} P. B. Gibbons and R. A. Mathon. Group signings of symmetric balanced incomplete block designs. \textit{Ars Combinatoria} \textbf{23A} (1987), 123--134.
\bibitem{gklo} S. Glock, D. K\"uhn, A. Lo and D. Osthus. The existence of designs via iterative absorption: hypergraph $F$-designs for arbitrary $F$. \href{https://arxiv.org/abs/1611.06827v3}{arXiv:1611.06827v3}.
\bibitem{gm} C. D. Godsil and B. D. McKay. Constructing cospectral graphs. \textit{Aequationes Mathematicae} \textbf{25} (1982), 257--268.
\bibitem{ghs} M. Greig, S. P. Hurd and D. G. Sarvate. General constructions of $c$-Bhaskar Rao designs and the $(c,\lambda)$ spectrum of a $c$-BRD$(v,k,\lambda)$. \textit{Discrete Mathematics} \textbf{274} (2004), 77--92. \href{https://doi.org/10.1016/S0012-365X(03)00081-5}{doi:10.1016/S0012-365X(03)00081-5}.
\bibitem{hartmann} S. Hartmann. Superpure digraph designs. Preprint, Universit\"at Rostock, 2001. \url{https://www.math.uni-rostock.de/math/pub/preprints/preprint/2001/pre01_02.pdf}.
\bibitem{karamanlisdodos} M. Karamanlis and P. Dodos. Forbidden sparse intersections. \textit{Forum of Mathematics, Sigma} \textbf{13} (2025), e99. \href{https://doi.org/10.1017/fms.2025.10067}{doi:10.1017/fms.2025.10067}.

\bibitem{ko} D. Kim and S. O. Eigenvalues and parity factors in graphs. \href{https://arxiv.org/abs/2111.12966}{arXiv:2111.12966}.
\end{thebibliography}
